\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs}
\usepackage[top=27mm,bottom=28mm,left=28mm,right=28mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{17,62,94}
\definecolor{link}{RGB}{11,83,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=link,urlcolor=link,
            bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\Alb}{Alb}

\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\PSL}{PSL}

\DeclareMathOperator{\Span}{span}

\newcommand{\shorttitle}{An exponential threshold for definable Zarankiewicz graphs}
\hypersetup{pdftitle={An exponential threshold for definable Zarankiewicz graphs},
  pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory over finite fields},
  pdfkeywords={Zarankiewicz problem, definable graphs, finite fields, tangent spaces}}
\title{\bfseries An exponential threshold for\\ definable Zarankiewicz graphs}
\author{\href{https://orcid.org/0009-0001-4667-150X}{Bernardo Quintero}}
\date{29 December 2026}

\begin{document}
\maketitle
\begin{abstract}
How many common neighbours must some $s$ vertices have at the
K\H{o}v\'ari--S\'os--Tur\'an density?
We consider bipartite graphs over $\F_q$ defined by fixed first-order
formulas, with $O(q^s)$ vertices in each part and $\Omega(q^{2s-1})$
edges. The least achievable bound on all such common neighbourhoods
grows exponentially in $s$. This order persists in every fixed
characteristic and even when the $s$ vertices must come from
an arbitrary subset of one part that retains the requisite edges.
We prove a concentration theorem for rational points
on a variety covered by subvarieties of low degree or small linear
span. A limit of linear spaces handles inseparable maps. A separate argument produces many
rational copies with the prescribed orientation.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose we want a bipartite graph on two sets of about $q^s$ vertices
with about $q^{2s-1}$ edges. A natural construction takes the vertices
to be points over $\F_q$ and joins two points when a polynomial
vanishes. To keep the common neighbourhoods of $s$ vertices small,
one might control the degrees of the resulting systems of equations.
There is a second possibility. A system with many geometric solutions
can have very few rational ones. Even $y^m=a$, for $a\ne0$, has
just one solution in $\F_q$ and $m$ over its algebraic closure
when $m$ is coprime to $q(q-1)$.

We show that neither approach, even with arbitrary first-order tests,
can keep all these common neighbourhoods subexponential in $s$.
The distinction between the two approaches matters in the proof.
We must first force a large number of geometric solutions and then
realise many of them over the ground field \emph{on the same inputs}.

\subsection{The threshold}

Write $P_0$ for the rows and $X_0$ for the columns of a simple
bipartite graph. A \emph{prescribed rectangle} consists of $s$ distinct
columns and $t$ distinct rows, with all $st$ edges present. We always
take $t\ge s$. When $t>s$ a set of $s$ rows can have any number of
common columns without itself witnessing a prescribed rectangle.

A \emph{definable family} is given by three fixed first-order formulas
in the language of rings, one for each vertex set and one for adjacency.
The tuple lengths and number of field parameters are fixed.
The parameter values can vary freely with $\F_q$. We require
$|P_0|,|X_0|\le Cq^s$ for a fixed $C$ on the members under
consideration. One may also enforce a uniform bound for every
parameter tuple. The counting theorem of~\cite{CDM} distinguishes
by formulas the parameters of dimension at most $s$ in both parts.
Declare both parts empty on all other parameters. This preserves
every sufficiently large admissible member, with a possibly larger
fixed constant for the whole family.
The field size and its relation
to the number of vertices are part of the model. In particular, the
number of variables in the formulas can exceed $s$.

For fixed $s$ let $\tau(s)$ be the least $t\ge s$ such that a
definable family has members with
\[
                     e(G)\ge c q^{2s-1}
\]
and no prescribed rectangle for some $c>0$ along an unbounded
sequence of field orders. For a given prime $p$ let $\tau_p(s)$
be the same minimum with the fields restricted to extensions of
$\F_p$. We first fix $s,t$ and all the defining data and let $q$
grow. Only then do we compare the thresholds for different $s$.
In particular the formula complexity can depend on $s$.

\begin{theorem}[Exponential threshold]\label{thm:threshold}
For all sufficiently large $s$ and every prime $p$,
\[
       2^{\lceil s/48\rceil}-1
           \ \le\ \tau(s)\ \le\ \tau_p(s)
           \le\ \big\lfloor 2^{s+40\sqrt s}\big\rfloor+1.
\]
\end{theorem}

Thus $\log_2\tau(s)=\Theta(s)$, uniformly also for the thresholds
in prescribed characteristic. The base remains open.
The lower bound survives two relaxations. We may first select
the columns by any rule, even one not expressible in the language of
fields, and we may discard $o(q^s)$ rows. The required edge count
then refers to the graph that remains. The upper bound already holds
without these relaxations.

If both orientations of $K_{s,t}$ are forbidden, the same lower
bound holds. In this case we obtain the upper bound
\[
      \big\lfloor\Lambda^s2^{84\sqrt s}\big\rfloor+1,
       \qquad \Lambda=4(135/16)^{1/16}.
\]
The examples in Section~\ref{sec:examples} work over all sufficiently
large finite fields for each sufficiently large $s$. They adapt the
constructions of~\cite{Cut} to fixed formulas in arbitrary
characteristic.

\subsection{Packing and the gap in the exponent}

The lower bound is a consequence of a packing result. Write
$e_G(A,C')$ for the number of edges from rows in $A$ to columns
in $C'$. Set
\begin{equation}\label{eq:range}
              T_s=\max\{2s-4,\ 2^{\lceil s/48\rceil}-2\}.
\end{equation}

\begin{theorem}[Prescribed rectangles]\label{thm:packing}
Fix $s\ge7$, $s\le t\le T_s$, a definable family and $\delta>0$.
There are $\varepsilon,\gamma>0$ such that, for all sufficiently
large $q$, the following holds for every member $G$ of the family.
If $A\subseteq P_0$ and $C'\subseteq X_0$ satisfy
\[
       |P_0\setminus A|\le\varepsilon q^s,\qquad
                         e_G(A,C')\ge\delta q^{2s-1},
\]
then $G[A,C']$ contains at least $\gamma q^{2s-1}$ pairwise
edge-disjoint prescribed rectangles.
\end{theorem}

The constants are uniform in the field, the parameter values and
the two subsets. For the entire definable graph the edge count has
an additional property. By the counting theorem of Chatzidakis,
van den Dries and Macintyre~\cite{CDM}, a nonempty definable set
has size comparable to an integral power of $q$, with the positive
leading coefficients drawn from a fixed finite set. Thus excluding
a positive density at one power saves a whole power.

\begin{corollary}[Whole graphs]\label{thm:whole}
For $s,t$ as in Theorem~\ref{thm:packing}, the absence of a prescribed
rectangle in a member of a definable family implies
$e(G)=O(q^{2s-2})$ uniformly in the field and parameters for fixed
$s,t$ and fixed family. With $n=q^s$ vertices in each part the sharp
exponent in this model is $2-2/s$.
\end{corollary}

\begin{proof}
The upper bound follows from Theorem~\ref{thm:packing} with the
full parts and the counting theorem. For the lower bound take the
common zero set of two independent random polynomials of degree
at most $2s-2$ in the two vertex tuples, as in~\cite[Section~2.1]{I}.
On any specified $s$ by $s$ grid, products of the two families of
Lagrange indicators interpolate all functions. Each individual
indicator uses at most $s-1$ affine linear factors. The expected
number of complete grids is at most $1/(s!)^2$, while the edge count
has mean $q^{2s-2}$ and variance at most its mean by pairwise
independence. Hence one can choose coefficients with no complete
grid and at least half the expected number of edges. Since $t\ge s$,
this excludes the prescribed rectangle.
\end{proof}

The counting theorem need not apply to an arbitrary subset of the
columns. In that setting Theorem~\ref{thm:packing} gives a uniform
little-oh conclusion at the larger scale. Swapping the two parts
of the original definable graph prescribes the other orientation.
For an ordinary loopless definable graph the bipartite double cover
gives the same upper bound as Corollary~\ref{thm:whole}, since the
two parts of a rectangle project to disjoint vertex sets.

\subsection{Relation to earlier results}

The classical star count of K\H{o}v\'ari, S\'os and Tur\'an~\cite{KST}
gives $O(n^{2-1/s})$ edges for two parts of size $n$ in the
prescribed problem. Norm graphs~\cite{KRS,ARS} and random algebraic
constructions~\cite{Bukh15,Bukh,CLYY} attain this scale in different
ranges of $t$. Bukh~\cite[Theorems~1 and~2(a)]{Bukh} obtained
sufficient thresholds with exponential bases $9$ for ordinary graphs
and $3$ for prescribed parts at balance. The constructions
in~\cite[Theorems~1 and~2]{Cut} give base $2$ for prescribed parts
and $\Lambda$ for ordinary graphs. The lower bound in~\cite[Theorem~12]{Cut}
concerns a particular method of certifying the number of geometric
solutions by weighted degrees. Here the restriction is on the
description of the graph. A construction need not present any
certificate for the sizes of its common neighbourhoods.

Milojevi\'c, Sudakov and Tomon~\cite[Theorem~1.3]{MST} allow arbitrary
point sets over a field and a Boolean combination of polynomial zero
tests. At equal ambient dimensions $s$ and part sizes $q^s$, their
upper bound has order $q^{2s-1}$. The model here allows quantifiers
and fixes the field scale. In this model~\cite[Theorems~1.1 and~1.2]{I}
gives an exponent gap when both orientations are forbidden, over
a range of $t$ reaching $\lfloor s/2\rfloor(s-2)$ for $s\ge14$.
The argument there can use whichever of two geometric degrees is
larger. The present proof needs a lower bound on a specified one
of the two. In~\cite[Theorem~1.1]{II} both vertex sets may be
arbitrarily thinned, at the price of a smaller range and a different
saving. Theorem~\ref{thm:packing} allows unrestricted thinning on the
input side alone and prescribes the orientation.

The constants in~\eqref{eq:range} are asymptotic in their usefulness.
For $s\ge7$ the exponential term first beats $2s-4$ at $s=433$. It first
exceeds $\lfloor s/2\rfloor(s-2)$ at $s=865$. Neither comparison
restricts the validity of the theorem. No lower bound on a sufficient
$t$ for unrestricted extremal graphs follows from our result.

\subsection{How the proof works}

Start with a graph that still has many edges after all prescribed
rectangles have been destroyed. Its surviving edges force an
incidence variety with two $s$-dimensional parameter spaces.
Take $s$ general columns. The number $D$ of their common geometric
rows is finite. The marked-cover argument of~\cite{I} will give
$D-2$ simultaneous rational rows on many inputs. To contradict the
assumed exclusion, we therefore want $D$ to be large.

At an isolated common row, every missing independent linear
condition doubles a lower bound on the local intersection length.
Thus \(M=\lfloor\log_2D\rfloor\) measures how many such conditions we
can lose. If \(M\) is small, we use the resulting restriction to find
a large family of rows with a simple projective image. Either its
linear span is small or its degree is low. Both alternatives force
many rational points into too few linear spaces, in conflict with
the common-neighbour bound. The geometric estimate that treats both
alternatives also applies to varieties unrelated to graphs
(Theorem~\ref{thm:tangent}).

There are two obstacles. First, many columns at a row can have the
same normal. We group such columns into irreducible fibres and impose an
entire fibre on a second row. Its equations give only one linear
condition at the first row. On a
suitable family of rows, however, we can arrange that they cut away
at least two dimensions. This difference drives a descent.
Second, in positive characteristic a differential may vanish on
an entire moving family. We follow that family along a formal curve
and take a limit of graphs of linear maps. The limit can contain
vertical directions, and those directions retain information that
would disappear under differentiation.

Section~\ref{sec:scheme} reduces the packing problem to a geometric
degree estimate. Section~\ref{sec:model} verifies the incidence model
with the prescribed orientation. Sections~\ref{sec:isolation}
and~\ref{sec:tangent} give the local length and concentration estimates.
Sections~\ref{sec:large} and~\ref{sec:small} treat large and small
images of the normal map. We return to rational points
in Section~\ref{sec:transfer} and construct the examples
in Section~\ref{sec:examples}. Section~\ref{sec:questions} asks how far
the exponential rate can be sharpened.

\section{From a packing to a degree estimate}\label{sec:scheme}

Put $N=2s-1$. Suppose Theorem~\ref{thm:packing} fails. Take a
sequence with $q\to\infty$, at least $\delta q^N$ edges on the
chosen sets, $o(q^s)$ missing rows and maximum packing size $o(q^N)$.
This follows by taking both proposed constants to zero while increasing
the field-size threshold. Delete the edges of a maximal packing.
There are still $\gg q^N$ surviving edges and they satisfy
\begin{equation}\label{eq:side}
       \text{each set of $s$ distinct columns has at most }
            B_0=t-1\text{ common rows}.
\end{equation}
Only the smaller side of the rectangle is prescribed as input.
In particular, $B_0<2^{s-2}$ by~\eqref{eq:range}.

\subsection{Separating the two graphs}

There is a minor difficulty before we can use the geometric
construction. The whole definable graph could have as many as
$q^{2s}$ edges. A graph on the chosen columns may even have most of
its edges at a few excluded rows.

By counting $s$-sets of neighbours of a row, a graph satisfying
\eqref{eq:side} on $m$ rows and $n$ columns has
$O(nm^{1-1/s}+m)$ edges. Applied before restoring the deleted edges,
this gives $e_G(A,C')=O(q^N)$. Partition the columns of $G$ by their
degrees to \emph{all} rows, using the uniform definability of the
counting strata in~\cite[Theorem~3.7 and Proposition~3.8]{CDM}.
No stratum of order greater than $q^s$ occurs for large $q$, since
the whole row set has size $O(q^s)$. There are three cases.
\begin{itemize}
\item Columns of degree $O(q^{s-2})$ carry only $O(q^{N-1})$ edges.
\item A column of degree comparable to $q^s$ still has $\gg q^s$
neighbours after removing the missing rows. Hence $C'$ contains only
$O(q^{s-1})$ such columns by the upper bound on $e_G(A,C')$.
Substituting this many columns and $O(q^s)$ rows, their surviving
edges number
$O(q^{N-1}+q^s)$ by the same star count.
\item All remaining columns have degree comparable to $q^{s-1}$.
\end{itemize}
Restrict the definable graph to the last class, leaving its rows
unchanged. This graph, denoted by $G_0$, has $\asymp q^N$ edges,
and its arbitrary surviving subgraph has $\gg q^N$ edges.
On the selected parts of $G_0$ only $o(q^N)$ edges were deleted.
All three assertions will be used separately. In particular we shall
avoid applying a definable counting theorem to the survivor set.

\subsection{Fields, parameters and point counts}

We give details of our conventions because two uses of generic points
in the proof require rational data. Fix a nonprincipal ultrafilter
on the sequence and write $F$ for the ultraproduct of the fields,
$\kappa=\overline F$. An assertion about the factors is understood
on a set in this ultrafilter. Constants in order estimates are
standard real numbers. A failure of a uniform assertion would give
a sequence with this same failure. We can therefore pass to
ultraproducts in the contradiction argument.

We use the conventions of~\cite[Section~3.1]{I}. The field $F$
is perfect. On each fixed finite extension of $F$ we have the
automorphism induced by $x\mapsto x^q$ in the finite factors.
They give a compatible topological generator $\sigma$ of
$\Gal(\kappa/F)$. Further ultraproducts of marked choices in the
factors will give elementary extensions of $F$, with the same
generator on $\kappa$. Indeed a formula in the original parameters
has truth value independent of a marked choice. Working on each
extension of fixed degree gives compatibility by the same argument.

Here is how to retain counts for sets that need not be definable.
Take the index set of pairs $(i,u)$, where $i$ indexes a finite factor
and $u$ is an eligible choice in that factor. Eligibility includes
all required numerical lower bounds, with fixed constants, even when
they concern an arbitrary set of retained edges. Use an ultrafilter
extending the pullback of the original one and requiring avoidance of
each proper closed subset of the parameter image over $\kappa$.
In each application point counts show that every finite list of such
exclusions still leaves eligible choices on a member of the original
ultrafilter. This gives the finite intersection property.
The resulting field is an elementary extension as above. The chosen
parameter is general over $\kappa$, and the counts hold in its finite
factors by construction. We need no first-order expression for a
cardinality bound on the retained graph.

Every auxiliary variety and morphism used to count points has
a fixed finite presentation once chosen over $F$. We use spreading
on opens as in~\cite[Section~3.1]{I}. In particular, dimension,
geometric integrality, smoothness and the finite diagrams on the
indicated opens hold in the factors. These are finite-presentation
assertions. One can descend the data to a finitely generated
subring, use the constructible conditions at the generic point and
invert finitely many nonzero elements. For geometric irreducibility
and fibre dimensions see~\cite[Tags 0559 and 05F6]{Stacks}.
Fixed-format varieties of dimension $a$ contribute $O(q^a)$
rational points, uniformly also in a fixed family. A geometrically
integral variety defined over the ground field contributes
$q^a+O(q^{a-1/2})$ by Lang--Weil~\cite{LW}. The upper estimate
also applies to the rational points lying on a proper geometric
exception defined over a fixed extension. For instance, one can
expand its equations in a basis of that extension.

We write $\dim_L z=\trdeg_L L(z)$ for a tuple, and
$\operatorname{loc}(z/L)$ for its reduced locus. We take algebraic
closures in a common sufficiently large algebraically closed field.
For a subvariety over an algebraically closed field in a fixed chart, a \emph{code} records its reduced
projective closure by the spaces of homogeneous equations through
a degree sufficient to generate its ideal. We take reduced row
echelon bases in a fixed monomial order. Such a code recovers the
variety over its field of definition and is equivariant for field
automorphisms. Any two sufficient degree cutoffs give the same
field, since the higher spaces are obtained by linear algebra.
Components can be listed over finite extensions. For divisors we
also record the multiplicities. This convention avoids any
assumption that an arbitrary choice of defining equations descends.

\subsection{The degree to be estimated}

Proposition~\ref{prop:model} constructs an incidence variety with a
space $P$ of rows and a space $X$ of columns. A matrix entry becomes
a point of a divisor $\Delta$ in $P\times X$. For $s$ general
columns, let $D=D_P$ be the number of their common geometric rows.
The analogous number for $s$ general rows is $D_X$. Keeping the
first degree separate is essential. The rational-point argument
must start with the columns we have retained. Throughout the
degree argument write $M=\lfloor\log_2 D\rfloor$.

\begin{theorem}[One geometric degree]\label{thm:degree}
In the model of Proposition~\ref{prop:model},
\[
              D\ge\max\{2s-2,\ 2^{\lceil s/48\rceil}\}.
\]
\end{theorem}

\begin{proof}
The first bound is part of the proposition and gives $M\ge3$.
To prove the second bound we show that $s\le48M$.
At a general row the tangent hyperplanes
to the incident column divisors form a family of some dimension $\mu$.
For $\mu\ge3M+3$, Proposition~\ref{prop:large} gives $s\le2+38M$.
For $\mu\le3M+2$, Proposition~\ref{prop:small} gives $s\le48M$.
\end{proof}

Thus $D\ge t+2$ throughout~\eqref{eq:range}. Section~\ref{sec:transfer}
explains the loss of two solutions when passing to the ground field.
The proof of Theorem~\ref{thm:degree} uses the upper bound on common
rows only on a dense subgraph. The passage back to the ground field
also uses the full definable graph, where this upper bound may fail.

\section{A model in the prescribed orientation}\label{sec:model}

The geometric reduction must preserve the distinction between rows and columns.
The hypothesis bounds common rows of columns, and gives no bound on common
columns of rows. We first record a counting device that recovers the particular
linear estimates needed in the second orientation. Throughout this section all
constants may depend on the fixed formats, the density and $s$.

\begin{lemma}[The pivot estimate]\label{lem:pivot}
Fix an integer $e\ge2$. Let $\mathcal X$ be an indexed set of $O(q^e)$ column
vectors in a vector space over $\F_q$. Let $\mathcal P$ be an indexed set
of $O(q^s)$ nonzero row forms, with a retained incidence relation satisfying
\eqref{eq:side}. Each row has $\gg q^{e-1}$ retained neighbours, all
annihilated by its form, and annihilates at most $O(q^{e-1})$ columns in
$\mathcal X$. Repeated vectors and repeated forms are counted with their
indices. For every rational vector subspace of the space of forms of rank $R$,
the number of its row occurrences is
\begin{equation}\label{mod:pivot-bound}
                         O(q+q^{R-e+1}).
\end{equation}
Moreover, each projective form has bounded multiplicity. The assertion
holds also when $e<s$.
\end{lemma}
\begin{proof}
Fix the subspace and let $m$ be the number of rows under consideration.
Restrict the evaluation vectors of all columns to the span of these forms,
and let their span have rank $R'\le R$. Every row is nonzero on this span unless the whole indexed target has
$O(q^{e-1})$ elements. In the latter case counting $s$-subsets of retained
neighbours immediately gives $m=O(1)$, and proves the assertion. We may
therefore assume that every row cuts a proper hyperplane of the evaluation
span.

Put $j=\max(0,R-e)$. If $R-e\ge s$, the assertion follows from
$m=O(q^s)$. We can therefore assume $j\le s-1$. On each row grow an
ordered list of linearly independent retained column vectors. Stop when
their span contains at least half its retained neighbours, or after $j$
steps. At each continuing step there are $\gg q^{e-1}$ choices. Give
these choices equal conditional probability. Some stopping length
$i\le j$ accounts for a positive proportion of the total probability
summed over the $m$ rows. Every path of length $i$ has probability
$O(q^{-i(e-1)})$. There are consequently
$\gg m q^{i(e-1)}$ terminal row--list pairs of that length.

Fix a terminal list and project the other column vectors modulo its span.
Partition them by projective value, with a separate class for zero.
For a row containing the pivots each such class either lies wholly in its
kernel or misses its kernel. At a concentration stop use the zero class
alone. At any other stop $i=j$ and the nonzero classes in the row kernel
number
\[
                         O(1+q^{R'-j-2})=O(q^{e-2}).
\]
Thus in every case the classes being used contain
$\gg q^{e-1}$ retained neighbours. The classes with fewer than $2s$
retained neighbours contribute $o(q^{e-1})$ and can be discarded.
Remove the pivot indices from all completions.

Write $u$ for the number of retained indices in a class and $N$ for its
full size after removing the pivots. Give each ordered selection of
$s-i$ distinct indices in that class weight $N^{1-(s-i)}$. On a fixed
row the sum of these weights is at least a constant times
\[
 \sum u^{s-i}N^{1-(s-i)}
 \ge \frac{(\sum u)^{s-i}}{(\sum N)^{s-i-1}}
 \gg q^{e-1}.
\]
Here $\sum N=O(q^{e-1})$ uses the full-zero bound, and the middle
inequality is H\"older's inequality. When $s-i=1$ it is simply an
equality. For a fixed pivot list the sum of weights of all possible
completions, without imposing a row, is at most $O(q^e)$, since each
class contributes at most its size. Every completed list has $s$
distinct column indices, so \eqref{eq:side} allows it on at most
$B_0$ rows. There are $O(q^{ie})$ pivot lists. Comparing both counts gives
\[
       m q^{(i+1)(e-1)}\ll q^{ie+e},
       \qquad m\ll q^{i+1}\le q^{j+1}.
\]
This is \eqref{mod:pivot-bound}.

For the stronger multiplicity assertion fix a projective form. All its
rows have their neighbours in the same set of $O(q^{e-1})$ column
indices. Counting $s$-subsets of these neighbours gives
$m q^{s(e-1)}\ll B_0 q^{s(e-1)}$, so $m=O(1)$.
No step identifies column indices having equal vectors. In particular the
proof and the stopping length remain valid for $e<s$.
\end{proof}

\begin{proposition}[The terminal model]\label{prop:model}
From the positive-density retained graph in Section~\ref{sec:scheme},
one obtains smooth geometrically integral varieties $P,X$ of dimension $s$
over a perfect pseudofinite field $F$, and a smooth geometrically integral
locally closed incidence hypersurface $I\subset P\times X$. Both projections have nonempty smooth
geometrically integral fibres of dimension $s-1$. Write $\Delta$ for
the reduced closure of $I$ in the restricted smooth product $P\times X$.
Every scheme fibre $\Delta_p$ or $\Delta^x$ is a geometrically integral
Cartier divisor, equal to the closure of its incidence fibre. It determines
its geometric parameter uniquely on its side.

The two ordinary common-neighbour covers for $s$ general inputs are dominant,
generically finite and separable. Their degrees satisfy
\begin{equation}\label{mod:degrees}
                          D_P,D_X\ge2s-2.
\end{equation}
Their natural geometric permutation groups contain $A_{D_P}$ and $A_{D_X}$.
For either cover independent lists of every length at most $s$ exist, where
an independent $j$-list has transcendence degree $js$ over $\kappa=\overline F$.
For $j<s$ these lists form one geometric orbit. For such a list, the input
points are general independent points of its proper common cut,
and adjoining the inputs to the field of the list gives a regular extension.

There is an unlabelled retained graph $H\subset I(\F_q)$ with
$\gg q^{2s-1}$ edges, satisfying \eqref{eq:side}, whose nonisolated vertices
all have degree $\gg q^{s-1}$. Every full closed neighbourhood on the fixed
opens has $O(q^{s-1})$ rational points, in either orientation. Separately
there are label spaces with maps
\[
             P_0\longleftarrow L_P\longrightarrow P,\qquad
             X_0\longleftarrow L_X\longrightarrow X .
\]
The rightward maps are finite on the chosen opens. The leftward
maps recover original vertices on the relevant labels, with bounded
fibres. There is a full definable relation $\Gamma$ on $L_P,L_X$
of size $\asymp q^{2s-1}$ supported over $I$. A labelled pair
in this relation is called legitimate. It projects to an edge of
$G_0$ and satisfies the finite matching conditions of the reduction. There are $\gg q^{2s-1}$ labelled edges
above surviving edges on $A,C'$, including lifts for all edges of $H$. At any fixed label distinct neighbouring labels have
distinct original projections. Every complete configuration in the labelled relation with both parts nonempty therefore projects
to distinct original vertices within both parts. 
In either orientation the full relation supplies a geometrically
integral finite \'etale cover $T\to P$ and a geometrically integral
certificate variety $Y_0$ with compatible maps
\[
         T\times_P I\longleftarrow Y_0\longrightarrow L_X.
\]
The first is dominant and generically finite. The row label is
recovered on perfect-field points by inverting a finite radicial
surjection $L_P^\circ\to T$ on opens of a row-label component.
Each rational certificate point gives a legitimate labelled edge.
One may choose a piece carrying $\gg q^N$ labelled lifts of survivors
before the representative selection defining $H$.
\end{proposition}

\subsection{Reduction and independent lists}

\begin{proof}[Proof of Proposition~\ref{prop:model}]
For clarity we give the counting replacements needed for the
geometric reduction, then check the degree and group arguments separately.
For $m$ rows and $n$ columns the elementary star count under
\eqref{eq:side} gives
\begin{equation}\label{mod:star}
                            |E|\ll n m^{1-1/s}+m.
\end{equation}
Indeed $\sum_p\binom{d(p)}s\le B_0\binom ns$, and convexity, after
separating degrees below $s$, gives the displayed bound. A row
projection of dimension below $s$ would give $O(q^{2s-2+1/s}+q^{s-1})$
edges. A column projection of dimension below $s$ would give
$O(q^{2s-2}+q^s)$ edges. Thus both
projection dimensions in the certificate reduction are $s$.

The other numerical step in \cite[Sections~3--5]{I} is bounded multiplicity
when passing from vertices to divisor parameters. Suppose $\ell$ high-degree
labels share a neighbourhood contained in $O(q^{s-1})$ vertices. For row
labels, count $s$-sets of their retained neighbours to obtain $\ell=O(1)$.
For column labels apply \eqref{mod:star} to these $\ell$ columns and their
$O(q^{s-1})$ possible rows. It gives
\[
 \ell q^{s-1}\ll
 \ell q^{(s-1)(1-1/s)}+q^{s-1},
\]
again implying $\ell=O(1)$. Local injectivity of the incidence lifts makes
these counts valid for original vertices.

These two counts suffice for the reduction in~\cite[Sections~3--5]{I}.
Table~\ref{tab:directions} records the later arguments where exchanging
the parts would also require a different estimate.

\begin{table}[htbp]
\caption{Where the orientation matters in Proposition~\ref{prop:model}. The
references in the first column are to~\cite{I}.}\label{tab:directions}
\centering\small
\begin{tabular}{@{}p{.37\linewidth}p{.58\linewidth}@{}}
\toprule
Earlier argument & Argument with $s$ prescribed columns\\
\midrule
Projection dimensions, \S3 & Use \eqref{mod:star} with the two sizes in their given order.\\
Multiplicity of labels, \S3.4 & Count column sets at row labels and use \eqref{mod:star} for column labels.\\
Independent lists, Lemma 6.4 & Count solution rows first. Obtain solution columns from a full independent rectangle.\\
Row rank, Theorem 7.4 & Use Lemma~\ref{lem:pivot} with $e=s$.\\
Mixed class, Lemma 8.5 & Take the trace over solution rows only.\\
Row class fibres, Lemma 9.2 & Apply Lemma~\ref{lem:pivot} on a fibre, keeping the target fixed.\\
Collisions of solution rows, \S\S16.3--16.4 & Grow a retained configuration inside one neighbourhood instead of bounding the common neighbours of rows.\\
\bottomrule
\end{tabular}
\end{table}

The geometric steps of the reduction are unchanged. One takes
relative algebraic closures of the singleton vertex fields, separates
neighbourhoods by their normalized equation spaces, and uses the normal
evaluation test to make the two ordinary star maps separable. Nontrivial
pair extensions are matched by finite covers on both sides. Each match
strictly decreases both positive geometric degrees, so the process stops.
The pair-field independence argument and its square argument then give
integral general pair cuts in both directions. Twisting the finite covers
over $F$ preserves a positive fraction of rational edges. Radicial changes
are bijective on rational points over perfect fields. This proves that
the reduction applies with the two replacements just established,
without any opposite common-neighbour bound.

We explain why we may use the scheme fibres of the closed divisor.
An integral hypersurface $\Delta$ in the smooth product is Cartier,
and $\dim(\Delta\setminus I)\le 2s-2$. Over a geometric generic row
the fibre is a Cartier divisor on a smooth variety, pure of dimension
$s-1$ with no embedded points. At most an $(s-2)$-dimensional part
lies outside $I$. The dense smooth integral incidence fibre therefore
has the whole divisor as its scheme closure. Geometric integrality
and the dimension bound for the boundary persist over a dense open
$P'$ by~\cite[Tags 0559, 0578 and 05F6]{Stacks}. Similarly choose $X'$.
Only finitely many geometric rows of $P'$ lose their entire fibre
on restricting to $X'$. Each such fibre is a divisorial component
of $X\setminus X'$, and distinct rows have distinct closures.
Remove these rows and the analogous columns. This removes no further
whole fibres since $s-1>0$. The surviving closures still separate
the parameters, as one can take their closures in the old opens.

The dimension bound for rational points on a fixed-format
divisor gives both full degree caps $O(q^{s-1})$. The label and certificate
constructions in \cite[Sections~3--5]{I} preserve bounded multiplicity and
local injectivity. A complete configuration has distinct original row
projections by looking at one of its column labels, and distinct original
column projections by looking at one row label. The certificate construction of~\cite[Section~5]{I} can be made
before choosing representatives. Select a row-label stratum carrying
$\gg q^N$ labelled lifts of survivors. Lower-dimensional strata cost
$O(q^{N-1})$ edges by the degree caps. After taking the separable part
over $P$, apply~\cite[Lemma~3.1]{I} to the legitimate formula with
the column label as a coordinate. One of the finitely many certificate
pieces still carries $\gg q^N$ such lifts, so has dimension $N$ and
dominates the integral variety $T\times_P I$. Keep the map to $L_X$
before removing any inseparable part. We may equally choose pieces for
stars centred at a column. These choices do not force an arbitrary
positive-density set of labelled edges into a preassigned certificate
piece.

Choose one label per underlying vertex,
independently and uniformly, and keep only these lifts. Bounded
multiplicity leaves positive density in expectation, so fix a choice
with this property. Local injectivity on complete configurations,
proved above, transfers the exact bound $B_0$ to $H$. Successively delete vertices of degree below
$\delta_1 q^{s-1}$. Since both vertex classes have $O(q^s)$ points, the total
cost is $O(\delta_1 q^{2s-1})$, and a sufficiently small fixed $\delta_1$
leaves the asserted minimum degrees.

The proof of \cite[Theorem~6.2]{I} uses only separation, integral general
pair cuts and separability of the star maps. Thus a cut by $j<s$ general
vertices is geometrically integral of dimension $s-j$ in either direction.
Two general points on it are jointly general on the opposite variety.
No count with reversed stars is used in that proof.

We first construct independent lists of solution rows. Count one column
with $1\le j<s$ distinct retained rows. There are
$\gg q^{s+j(s-1)}$ such stars. Their geometric space is integral of that
dimension and dominates $P^j$. A fixed proper closed exception in $P^j$
therefore costs $O(q^{s+j(s-1)-1})$ stars. Distributing the remaining stars
among $O(q^{sj})$ row tuples and choosing $s$ distinct common columns gives,
by convexity,
\[
                 \gg q^{sj}(q^{s-j})^s=q^{s^2}
\]
rectangles. A proper closed exception on the column tuple costs only
$O(q^{s^2-1})$ rectangles, because each $s$-tuple of columns has at most
$B_0^j$ ordered retained row lists. This proves existence of a component
of the ordered solution-list cover dominant over $P^j$.

Over a general row list the columns vary independently in the integral
proper cut. Its $s$th power is integral, so this component is unique and
its function field is regular over the row-list field. This gives one
orbit of independent lists. It also proves the closure dichotomy. If the
divisor of an additional solution does not contain the proper cut, the
$s$ input columns have at most $s(s-j-1)$ parameters over that solution
and the list, forcing the new row to contribute $s$ parameters. If it
contains the cut, a positive-dimensional family of such additional rows
would remain solutions after choosing the inputs generally on the cut,
contrary to generic finiteness. The additional row is then algebraic over
the list. This is the geometric part of \cite[Lemma~6.4]{I}.

\subsection{Ordinary degrees in both directions}

We check the two cases of the degree argument in~\cite{I}. If the incidence
bundle is an exterior product, use \cite[(8.1) and Lemma~8.2]{I} to
write a shortest equation on affine opens
$f(p,x)=\sum_{\nu=1}^R a_{\nu}(p)b_{\nu}(x)$. Both projective images are
nondegenerate. The rank argument of \cite[Lemma~7.3]{I} counts distinct
column vectors, so uses precisely \eqref{eq:side}. Writing $s=2k+\epsilon$
with $\epsilon\in\{0,1\}$, it gives $R\ge ks+\epsilon+1$.
The proof of \cite[Theorem~7.4]{I} now identifies the ordinary degrees with
the projective degrees of the images. The reason is that successive general
hyperplanes avoid all boundary components, and the last cut consists exactly
of the reduced ordinary solutions. Each cut spans a hyperplane in the
previous span. On the normalization this follows by dividing another
vanishing linear form by the cutting form, obtaining a pole-free function
on a projective integral variety.

Consequently the last solutions span rank $R-s$. A linearly independent
list of solutions is independent as a tuple of geometric points. Indeed
after $j<s$ independent entries, suppose the next entry contributes
$c<s$ parameters. Unless its divisor contains the preceding proper cut,
\cite[Theorem~6.2]{I} gives $s^2\le js+c+s(s-j-1)$, an impossibility.
That cut spans rank $R-j$, the full annihilator of the first $j$
vectors. Thus the next vector is in their span. This argument is inductive in both orientations
and does not presuppose existence of the next independent list. Since
$s\ge7$, the rank bound gives $R-s\ge2s-2$, proving both degree bounds
and existence of independent $s$-lists in this case. Where that
argument bounds points in low-rank spaces, its column estimate
\cite[Lemma~7.1]{I} uses the prescribed orientation. For rows the same
$O(q)$ estimate at rank at most $s$ follows from Lemma~\ref{lem:pivot}
with $e=s$. Thus no reversed count is implicit in this application.

In the mixed case begin with solution rows only. If an independent
$(s-1)$-list could not be extended, all remaining rows would be
algebraic over this list. Their total Albanese trace, including the
list itself, is symmetric in the input columns and rational by
separability. By regularity it is already defined over the list.
The trace argument of~\cite[Lemma~8.5]{I} now makes it constant by
varying one input on the common curve. The polarization and detection
argument there, using~\cite[Lemma~8.3]{I}, forces the mixed
homomorphism to vanish. Thus there are $s$ independent solution rows
over the general column tuple. This uses only the independent row
lists already constructed. Read this same rectangle with the inputs exchanged. Its
rows are jointly general and its columns have transcendence degree $s^2$,
so they form an independent $s$-list of solutions in the other orientation.

In either case, project an independent $s$-list of solution columns
to its first $j<s$ entries. The $s$ inputs then vary independently on
the geometrically integral proper cut, by the same dimension count as
for solution rows. Its integral $s$th power gives a single independent
orbit and regularity over the column list. The two alternatives for
an additional entry follow from containment of the cut exactly as
above. This uses only the geometric part of \cite[Lemma~6.4]{I}
for columns. We have supplied existence in the prescribed orientation.

For the degree bound apply the curve proof of \cite[Theorem~10.2]{I}.
We spell out why its numerical input remains available. The rank required
of a section span on a selected $d$-dimensional class fibre with
$d\ge2$ is $s+d-1$. As in~\cite[Lemma~9.2]{I}, fix the affine
target first and restrict the class map to the open of exact fibre
dimension. Proper exceptional sets on either side cost $O(q^{N-1})$
edges. Among $O(q^{s-d})$ rational class values one fibre contains
$\gg q^d$ vertices of retained degree $\gg q^{s-1}$. Pass to the
ultraproduct of these values. A geometric component carrying this
order of rational points has dimension $d$ and descends to $F$.
Otherwise its intersection with a distinct conjugate contains all
these points but has dimension at most $d-1$.

Use rational base points and exterior-product descent
\cite[Lemma~8.2]{I} on that component times the fixed target.
Trivialize the factor on the component on a dense open, leaving the
target unchanged. The resulting section span is defined over $F$.
On a column fibre each subspace of rank at most $s$ contains
$O(q)$ selected columns by \cite[Lemma~7.1]{I}. Thus the rank $R$
exceeds $s$. A random $s$-space contains $\gg q^{d+s-R}$ selected
columns in expectation, so $R\ge s+d-1$. On a row fibre, every selected row section vanishes on at most $O(q^{s-1})$
columns there and has $\gg q^{s-1}$ retained neighbours. With $R$
the rank of the span, Lemma~\ref{lem:pivot} gives
$q^d\ll q+q^{R-s+1}$, hence $R\ge s+d-1$.

We can now use the restriction map of~\cite[Proposition~9.1]{I}
and the genus bound of~\cite[Lemma~8.4]{I}. If the
opposite class image has dimension $\tau$ and $d=s-\tau$, the common-neighbour
curve has genus $g\ge\tau$. When $\tau\ge s-1$ its degree-$D$ bundle has
at least $s$ sections by~\cite[Lemma~10.1]{I}, using the independent
$s$-lists just constructed in both orientations. Clifford's inequality or Riemann--Roch gives
$D\ge2s-2$. When $d\ge2$ the restriction of the section span has at least
$s+d-1$ sections. If special, Clifford gives $D\ge2s+2d-4$.
If nonspecial, Riemann--Roch and $g\ge s-d$ give
$D\ge(s+d-1)-1+(s-d)=2s-2$. These arguments apply to either ordinary
degree. In particular they prove \eqref{mod:degrees} without a
characteristic-zero assertion about the normal maps.

\subsection{Closure and the natural actions}

For either solution set $\Omega$ of degree $D$, let $h_j$ be the number of
solutions algebraic over an independent $j$-list, for $0\le j<s$. The preceding
orbit and regularity statements give $h_0=0$, $h_1=1$ and a single
pointwise-stabilizer orbit outside each such closure for $j\le s-2$.
Every pair of distinct solutions is independent, by the integral pair-cut
statement. Averaging the intersection of the closure with translates of an
independent $s$-list gives
\begin{equation}\label{mod:closure}
 h_j\le \frac{jD}{s}<D,
 \qquad
 h_j-h_{j-1}\mid D-h_{j-1},
 \qquad
 h_j-h_{j-1}\mid h_\ell-h_{j-1}\quad(j<\ell<s).
\end{equation}
For the first inequality, at most $j$ members of an independent $s$-list
can be algebraic over $j$ independent entries. For divisibility take $1\le j<s$ and fix an
independent $(j-1)$-list $A$. If $y$ is in the closure of $(A,x)$ but
outside that of $A$, the dichotomy and equality of transcendence degrees
show that $x$ is algebraic over $(A,y)$. Thus the extension closures
partition the complement of the closure of $A$, and give the same
partition inside every larger closure. This proves the divisibilities.

We use the finite-group analysis of \cite[Sections~18--19]{I}, which rests
on the classification of finite simple groups. Its geometric hypotheses
are now available in both orientations. Its order bound counts independent
quadruples using \eqref{mod:closure}. Its exceptional-action exclusions use
only that bound, closure divisibility and the line-size bound obtained by
joining a point outside a closure to points inside it. Its sharp-transitivity
step uses \cite[Lemma~18.1]{I}. The latter applies to the nonempty collection
of components dominating both products, since position permutations act on
these components through the abelian normalizer quotients in the preliminary
group list. None of these steps counts opposite stars. The additional
exclusions needed before this list are the affine and higher-dimensional
projective actions in \cite[Section~16]{I}.

For $G_X$, acting on solution columns, those exclusions apply directly.
The only collision estimate there concerns columns in one retained row
neighbourhood. For $1\le h\le s$ fixed distinct columns, extension at a common
row to $s$ columns gives
\[
                    |N_H(x_1,\ldots,x_h)|=O(q^{s-h}).
\]
Indeed each common row has $\gg q^{(s-h)(s-1)}$ extensions, and the
$O(q^{s(s-h)})$ possible extensions have at most $B_0$ common rows.
This is exactly the estimate used by \cite[Lemma~6.1 and Section~16]{I}
in this orientation.

For $G_P$ we replace the collisions by a larger finite configuration in
one retained column neighbourhood. We give the replacement because reversing
the preceding estimate would not be justified. Put $Q=q^{s-1}$. For
$\gg q^s$ columns the retained row set $A$ has size $\gg Q$ in a full
neighbourhood $U=I^x(\F_q)$ of size $O(Q)$ at $x$. For any fixed
number $j$ the one-column star $S_j$ with $j$ rows is integral of
dimension $s+j(s-1)$. We write $G_j$ for a fixed dense open on which
the indicated configurations and their relations hold and $G_{j,x}$
for its fibre at $x$. A proper closed
exception therefore accounts for $O(q^{s-1}Q^j)$ stars. We may select
columns so that all the finitely many exceptions in the following construction
remove only $o(Q^j)$ tuples in their neighbourhoods.

We prove a uniform density assertion. For each fixed $\eta>0$,
each $1\le j\le s-1$ and \emph{every} $A\subseteq U$ of size at
least $\eta Q$, at least $c(\eta,j)Q^j$ ordered tuples
$T\in U^j\cap G_{j,x}$
generate a bounded finite configuration $\mathcal C(T)$ containing
at least $2^{j-1}$ distinct members of $A$. The constants are
positive and uniform on the selected columns for $q$ sufficiently
large in terms of $\eta,j$. We call $T$ the anchors.
They need not belong to $A$. The configurations, defined below for
the two actions, depend only on the anchors.

Apply this at $j=s-1$ to the retained sets. Over all selected
columns there are $\gg q^sQ^j$ such stars but only $O(q^{sj})$ anchor
tuples, with boundedly many choices of the retained configuration entries.
The quotient grows like $q^{s-j}=q$. Thus some fixed set of
$2^{s-2}$ distinct retained rows occurs at $s$ distinct columns, contrary
to $B_0<2^{s-2}$.

We explain first why the finite constructions used here descend. An
equivariant finite configuration in the closure of an independent tuple
can be encoded by coefficients of products of normalized linear factors,
including a separate encoding of each finite incidence relation. The
coefficients lie in the component field and are algebraic over the tuple
field. Regularity proved above puts them in the tuple field itself.
Arithmetic equivariance descends them to $F$. Ordering the finite factors
on a finite cover and removing its finite bad image ensures distinctness
and all required relations on a dense open. A distinguished singleton
output is rational on rational inputs. An unordered configuration is only
Frobenius stable, which is sufficient when counting its rational retained
entries. The input column is a general point of the proper common cut,
so all entries are generically incident to it in $I$ and lie in a
fixed affine chart of $P$. On each dominating component of the ordering
cover the closed incidence condition persists everywhere. Avoiding the
boundary $\Delta\setminus I$ and the complement of the chart are open
conditions. We impose both before removing the finite bad image.
This is the
descent argument of \cite[Section~16.2]{I}, now justified in this orientation
through length $s-1$.

We will need the same construction on \emph{derived} points.
In the solution cover each distinct pair of labels is independent.
Any such pair from a configuration, together with the first input
column, is therefore general on the one-column pair incidence by
the proper-cut description. Equivalently one can use double
transitivity and project the independent pair component to this
incidence. Thus for every derived pair the descended pair relation
agrees with the relation recorded on the configuration. This statement
can be checked after ordering the finitely many points. On each
ordering component the bad set is proper, and removing its finite
image gives simultaneous agreement. The same reasoning applies to
any derived independent subtuple.

All exceptional sets below are specified on \emph{full} stars.
For each of the finitely many lengths and conditions, averaging the
preceding global error bound allows us to require at most
$O(q^{-1/2}Q^j)$ bad tuples per selected column. In particular one
can sum a lower bound over dense subsets depending on an auxiliary
point and then remove bad tuples of the combined list. No genericity
is assumed of a choice made inside a dense subset.

\medskip
\noindent\emph{Affine configurations.}
Suppose first that the action is affine with elementary abelian regular
socle. The arithmetic normalizer acts by affine maps over the prime field.
For independent $T=(a_1,\ldots,a_j)$ take the cube
\[
 \mathcal C(T)=\left\{a_1+\sum_{i\in S}(a_i-a_1)
                      \mid S\subseteq\{2,\ldots,j\}\right\}.
\]
These entries are distinct. At each step the stabilizer of the preceding
entries fixes their affine span pointwise, whereas its independent extension
orbit has at least $2D/s>1$ members. An independent tuple is therefore
affinely independent. The operation $f(a,b,c)=a-b+c$ on independent
triples is fixed by their stabilizer and belongs to their closure, since
an independent extension would have more than one conjugate. It descends
as a rational singleton. Every triple from
$a,b,c,f(a,b,c)$ is independent by~\cite[Section~16.3]{I}.
Indeed each ordered projection to three positions is injective on
this orbit, and the orbit of independent triples contains more than
half of all ordered distinct triples by~\eqref{mod:closure}. To
extend the cube by the next anchor $w$, use $f(z,a_1,w)$ on each
previous entry $z\ne a_1$, and send $a_1$ to $w$. The pair $z,a_1$
is independent and $w$ is independent over the preceding anchors,
so these triples are independent. The new entries are in the
closure, including in characteristic two.

The density assertion is proved inductively for every positive-density
subset $A\subset U$. For $j=1$ it is immediate. For $2\le j\le s-1$ put
\[
  A_{b,c}=\{a\in A:(a,b,c)\in G_{3,x},\ f(a,b,c)\in A\}.
\]
Given $a,d\in A$ and $b\in U$, put $c=f(d,a,b)$ whenever defined.
The change $(d,a,b)\mapsto(a,b,c)$ over $x$ is birational on $S_3$,
with inverse given by $d=f(a,b,c)$. Outside a fixed proper exception
we therefore have $c\in U$ and $(a,b,c)\in G_{3,x}$. This produces
$\gg Q^3$ choices. Averaging yields $\gg Q^2$ pairs $(b,c)$ with
$|A_{b,c}|\gg Q$. Apply the induction hypothesis at length $j-1$ in
each such set, obtaining $\gg Q^{j+1}$ lists $(T,b,c)$ in total.
The old cube has exactly $2^{j-2}$ entries. Hence all of them,
including $a_1$, belong to $A_{b,c}$. Put $w=f(a_1,b,c)\in A$.
On the good open of these lists the cube
anchored at $(T,w)$ is the disjoint union of the old cube and
its translate. Indeed the old base point goes to $w$, and for
$z\ne a_1$
\[
                        f(z,b,c)=f(z,a_1,w).
\]
To check the open condition, $z,a_1$ form a general pair in the
column as explained above, and $b,c$ are free on its full fibre.
Thus $(z,a_1,b,c)$ gives a general four-row star. On it the identity
comes from an independent four-list, available since $4\le s-1$.
When $j=2$ only the base point occurs and this check is vacuous.
The change $(T,b,c)\mapsto(T,b,w)$ over $x$ is birational on $S_{j+1}$
since $c=f(w,a_1,b)$. In particular $(x,T,w)$ is general on $S_j$.
Each required condition therefore pulls
back to a dense open of the full $(j+1)$-star. This deals in
particular with $j=s-1$, when the $s$ auxiliary inputs on one column
need not form an independent list.

Removing the $o(Q^{j+1})$ bad tuples leaves the same order of
choices. Both retained halves belong to $A$ by definition of
$A_{b,c}$. For fixed $(T,w)$ there are $O(Q)$ decompositions, since
$b$ determines $c=f(w,a_1,b)$. This proves the required lower bound.

\medskip
\noindent\emph{Projective configurations.}
Finally suppose the socle is $\PSL_d(u)$ in its natural projective point
action or its dual, with $d\ge3$. The arithmetic normalizer preserves
lines. As in \cite[Section~16.4]{I}, the other points of the line on an
independent pair form too small an invariant set to meet the independent
extension orbit. The line belongs to the closure of the pair. Repeated
joining puts the span of a tuple in its closure, and existence of an
independent $s$-tuple forces $d\ge s$. Take $\mathcal C(T)$ to be its
whole projective span with its finite line relations.

Use two symmetric dense pair opens $G_2''\subset G_2'$ on $S_2$.
On $G_2'$ the descended line consists of $u+1$ distinct points in the
open fibre $I^x$. On $G_2''$ every distinct pair on that line belongs
to $G_2'$ and recovers the same line. These are the derived-pair
conditions proved above. Call a pair on $G_2''$ linked when its line
contains a third rational point. The rational-link calculation of \cite[Section~16.4.1]{I} applies
to the full neighbourhood here. To check its hypotheses, fix one solution
and the first input column. The residual geometric group is normal and
transitive on the other solutions, since the pair component over these
fixed data is integral by the proper pair cuts. The unipotent radical
and $\SL_{d-1}(u)$ calculation therefore give transitivity on ordered
collinear pairs. Lang--Weil on that component supplies $\gg Q$ links
from every point outside a fixed exception. This argument concerns full
incidence and uses no retained opposite stars.

For any dense $A\subset U$, Cauchy--Schwarz counts $\gg Q^3$ triples
$(a,b,v)$ with $a,b\in A$ both linked to $v\in U$. Discard $a=b$
and the exceptional triples, requiring in particular $(a,b)\in G_{2,x}''$.
The line through the two intermediate rational points meets the opposite
side of their plane at a unique point different from $a,b$. Frobenius
fixes this intersection, so it gives a third rational link.
Consequently $A$ has $\gg Q^2$ linked pairs. Choose a third rational
point $w$ for each such pair. We have $w\in U$ and $(a,w)\in G_{2,x}'$,
so the recovered line on $a,w$ leaves at most $u-1$ possible partners
$b$. Averaging gives $\gg Q$ values of $w$ with a
set $A_w\subset A$ of size $\gg Q$ whose members each have a retained
partner on their line with $w$, distinct from themselves and $w$.
Apply induction to $A_w$ at length $j-1$ and sum over $w$. Of the
$\gg Q^j$ resulting lists $(T,w)$ only $o(Q^j)$ fail the common
open conditions, since they are counted among all bad full stars.
Here $G_j$ requires $\mathcal C(T)\subset\mathcal C(T,w)$ as the
span of the first $j-1$ points, with $w$ outside this old span.
It also requires every distinct pair in the enlarged span to lie in
$G_{2,x}'$ and recover its line there. Each old entry in $A_w$ thus
adds a partner in $A$ inside the enlarged span but outside the old one.
Different lines through $w$ give distinct partners.
This doubles the number of retained entries and gives $\gg Q^j$ anchors.
It proves the required contradiction for the projective action as well.

Both exclusions now hold for $G_P$. Apply the preliminary reduction
of~\cite[Sections~19.1--19.2]{I} to both actions first. Only then
use the normalizer quotients for the opposite action in
\cite[Lemma~18.1 and Section~19.3]{I}. This leaves the natural
alternating and symmetric actions for $s\ge7$, as required.
\end{proof}

\section{The cost of a missing linear condition}\label{sec:isolation}

Work over algebraically closed extensions of $\kappa$.
Use affine opens in the two smooth varieties from
Proposition~\ref{prop:model}. The divisor $\Delta$ is Cartier on their
product. Write $\Delta_p$ for the column divisor of a row $p$ and
$\Delta^x$ for the row divisor of a column $x$. At $(p,x)\in I$ the
differential in the row variables of a local equation $f$ of
$\Delta$ defines a point
\[
                  \alpha_p(x)=[d_pf(p,x)]\in\PP(T_p^*P).
\]
Smoothness over $X$ makes the covector nonzero. Replacing the
equation by a unit multiple leaves the point unchanged.

For general $p$ these directions span $\PP(T_p^*P)$. Indeed on
the ordinary star of $s$ columns through $p$, generic separability
of the map to $X^s$ gives trivial relative tangent space at a general
star. Its relative tangent space is the common kernel of the $s$
covectors. Existence of such a star is a constructible condition
on $p$. We shrink the row open so this holds for every row.
We can impose the analogous condition on columns at the same time.
Shrinking either vertex open leaves dense opens of the remaining
fibres after removing any empty fibres. These choices can be made
over $F$. Before fixing a row or a column, we also take the smooth
affine opens over $F$ of \cite[\S8.1]{I} on which the two Albanese
maps and both mixed class maps are regular and the Poincar\'e
formula holds. We remove any resulting empty fibres as above.
All deletions from the incidence open have dimension below
$N$, so they cost $O(q^{N-1})$ rational edges, with bounded
multiplicities. Peeling again at a sufficiently small fixed
multiple of $q^{s-1}$ restores the minimum degrees while retaining
$\gg q^N$ edges.

At a fixed general $p$ we write
\[
 K=\overline{\kappa(p)},\quad V=T_pP,\quad n=s-1,\quad
 Q\subseteq\Delta_p,\quad \alpha=\alpha_p|_Q.
\]
Here $Q$ is a smooth dense open in $I_p$. We take it over $K$
and may shrink it. The image closure $Y\subseteq\PP(V^*)$ has
dimension $\mu$ and spans its ambient space. We may assume that
$\alpha$ has fibres of dimension $n-\mu$ over its image, by the
generic fibre dimension theorem. When we vary the row, the
normal map on $I$ before these last choices is defined over $F$.

\begin{lemma}\label{lem:local}
At an isolated intersection of $d$ local equations in a smooth
$d$-fold, let $u$ be the dimension of the span of their linear
parts. The local length is at least $2^{d-u}$.
\end{lemma}

\begin{proof}
Complete at the point and use $u$ equations as parameters. Eliminating
them leaves a power series ring $R$ of dimension $v=d-u$ with maximal
ideal $\mathfrak m$ and a parameter ideal $J\subseteq\mathfrak m^2$
generated by $v$ elements. For each positive integer $m$,
\[
 \binom{2m+v-1}{v}
 \le\operatorname{length}(R/J^m)
 \le\binom{m+v-1}{v}\operatorname{length}(R/J).
\]
The first inequality uses $J^m\subseteq\mathfrak m^{2m}$. For the
second, generate $J^j/J^{j+1}$ over $R/J$ by the degree-$j$ monomials
in the generators and sum over $0\le j<m$. Comparison of leading
terms proves the claim, including $v=0$.
\end{proof}

\begin{lemma}\label{lem:length}
For any $s$ columns in the fixed open $X$, the sum of local lengths
at their isolated common rows in $P$ is at most $D$. We use the
closed divisor $\Delta$, even for special incidences outside $I$.
\end{lemma}

\begin{proof}
The closed star in $P\times X^s$ is cut out by $s$ Cartier equations.
A star with one specified edge outside $I$ has dimension at most
\[
             (2s-2)+(s-1)^2=s^2-1,
\]
since the remaining columns vary on the row divisor. Hence the
generic fibre over $X^s$ is unchanged. It has length $D$.

Move the given tuple of columns along a formal arc on the smooth
space $X^s$ with general linear coefficients in local parameters.
We may extend the algebraically closed field to $\Omega$ to do this.
The generic point of the arc lies in the open where the fibre has
length $D$. Indeed the lowest nonzero homogeneous part of a nonzero
local function vanishing on the exceptional locus does not vanish
on a general choice of coefficients.

Let $\tau$ be the parameter of the arc. At an isolated special row
complete the pulled-back star at that point. In the ambient regular
local ring of dimension $s+1$ the lifted equations followed by $\tau$
are a system of parameters, hence a regular sequence. Thus the
completed star algebra is torsion-free over $\Omega[[\tau]]$.
It is finite over this ring. Its special algebra has finite length,
so the maximal-ideal and $\tau$-adic topologies agree, and lifting
a basis modulo $\tau$ generates by successive approximation. It is
therefore free of rank the special length.

These algebras count disjointly. The coordinate ring of the pulled-back
star in the affine chart maps to their direct sum. Modulo $\tau$ the
map is onto by the Chinese remainder theorem at the isolated points.
Nakayama's lemma gives surjectivity over $\Omega[[\tau]]$, since the
target is finite. Inverting $\tau$ now bounds the sum of the ranks
by $D$.
\end{proof}

For example, any isolated common row of $s$ columns has linear rank
at least $s-M$. We will use the same comparison after adding columns
to isolate a point of a positive-dimensional common locus.

\begin{lemma}\label{lem:units}
Let $Q$ be a smooth integral variety over an algebraically closed
field $L$. For an algebraically closed extension $L'/L$, every
regular unit on $Q_{L'}$ is a scalar in $L'$ times a unit on $Q$.
Also, on a smooth projective integral curve over $L$, any line bundle
after extension to $L'$ that is trivial on a fixed dense open over
$L$ has class defined over $L$.
\end{lemma}

\begin{proof}
For the first assertion use a normal proper compactification of $Q$.
The divisor of the unit is supported on the finitely many boundary
primes, which stay prime over $L'$. Thus it is the pullback of a
Weil divisor $B$ over $L$. Principality descends here. Indeed
$\mathcal O(B)$ and $\mathcal O(-B)$ have nonzero sections after
extension, so both have nonzero sections over $L$ by flat base change
for global sections. The divisorial sheaves commute with this extension
by restriction to the smooth locus and pushforward across codimension
at least two. The product of the two sections is a nonzero constant
by properness. Hence $B$ is principal. The quotient of two units
with this divisor is constant by normality and properness.
On the curve, a trivialization on the open gives a divisor supported
on the finite boundary, whose points are all defined over $L$.
\end{proof}

\section{Concentration on a projective variety}\label{sec:tangent}

Suppose a variety carries many rational points but few of them lie
in any one small rational linear space. How much freedom does this
leave for subvarieties through a general point? We shall bound their
degrees and the dimensions of their spans from below. The subvariety
can be defined over an arbitrary extension and may change with the point.
The difficulty is to turn that geometric information into a family of
\emph{rational} linear spaces with few parameters.

All notation in this section is local. Fix a nonprincipal ultraproduct
\(F=\prod_{\mathcal U}\F_{q_i}\), where \(q_i\) tends to infinity, and put \(k=\overline F\). A fixed presentation means finitely many equations, with fixed numbers of variables and fixed degrees, whose coefficients belong to \(F\) and are represented in the factors. Auxiliary equations chosen over \(F\) are represented in the same way. Statements about factors below hold on a member of \(\mathcal U\). The constants in point estimates may depend on this presentation. The good sets in the theorem can be arbitrary subsets of the rational points.

\begin{theorem}[Rational concentration]\label{thm:tangent}
Let \(V\) be a finite-dimensional \(F\)-vector space with a fixed basis, and let \(Y\subseteq\PP(V)\) be a geometrically integral projective variety of dimension \(d\) in a fixed presentation. Suppose that \(2\le c\le d\). In the finite factors let \(G_i\subseteq Y_i(\F_{q_i})\) satisfy \(|G_i|\gg q_i^d\), and suppose uniformly that every rational vector subspace \(W\subseteq V_i\) of dimension \(j\) satisfies
\begin{equation}\label{eq:tan-concentration}
 |G_i\cap\PP(W)|=O(q_i+q_i^{j-c+1}).
\end{equation}
Suppose an integral projective subvariety \(Y_0\subseteq Y\), over
an algebraically closed extension of \(k\), contains a general point
of \(Y\) over \(k\). Put
\[
  \delta=d-\dim Y_0,\qquad
  \nu=\dim\langle Y_0\rangle-\dim Y_0,\qquad
  m_0=\lfloor\log_2\deg Y_0\rfloor.
\]
Then
\begin{equation}\label{eq:tan-main}
            c\le 2+12\delta+\min\{7\nu,19m_0\}.
\end{equation}
\end{theorem}

For instance, taking \(Y_0=Y\) gives \(\deg Y\ge2^{(c-2)/19}\).
In one application we control only the span of \(Y_0\), in the other
only its degree. We will use a linear space through a general point
in both cases. For the degree bound it comes from taking a tangent
space at a different point of \(Y_0\).

\subsection{A limiting linear relation}

For a tuple \(z\), write \(h_E(z)=\trdeg_E E(z)\). Subspaces are encoded by their unique normalized matrices in a Grassmann chart. All loci in the following argument are reduced. Points and tangent vectors may lie in an arbitrarily large algebraically closed extension \(\Omega\).

\begin{lemma}\label{lem:tan-limit}
Let \(C\subseteq V_k\) be an integral affine cone of dimension \(r\), and let \(y\) be generic over \(k\). Put \(T=T_yC\). Suppose that a vector space \(S\subseteq V_\Omega\)
contains \(y\) and has code algebraic over \(k(y)\). Write
\(\gamma=r-\dim S\), allowing either sign, and set
\[
 \ell=h_k(S),\qquad E=\overline{k(S)},\qquad L=\operatorname{loc}(y/E).
\]
Fix a splitting \(V_E=S\oplus(V_E/S)\), write \(\pi\) for the quotient map, and fix a basis of the quotient. Set \(e=\dim\pi T\). On an open of \(L\) containing \(y\), choose over \(E\) a regular matrix \(B(z)\) whose \(e\) columns form a basis of \(\pi T_zC\). For any \(u\in\Omega^e\), define
\[
 D(u)=d_y[B(z)u]\colon T_yL\longrightarrow V_E/S,
\]
after base change to \(\Omega\), with the entries of \(u\) held constant. Then
\begin{equation}\label{eq:tan-limit}
 h_E(B(y)u)\le 3\ell+e-\gamma+\rank D(u).
\end{equation}
\end{lemma}

\begin{proof}
The dimension of \(L\) is \(r-\ell\), by algebraicity of \(S\) over \(k(y)\). The chosen frame exists by a nonzero rank minor. The larger minors vanish identically on \(L\), since they vanish at its generic point, so this frame has constant rank on an open.

Choose \(v\in T\) with \(\pi v=B(y)u\). We construct a linear relation \(\mathcal R\subseteq S\oplus(V_E/S)\) such that
\begin{equation}\label{eq:tan-relation}
 \dim\mathcal R=r-\gamma,\qquad h_E(\mathcal R)\le\ell,
 \qquad (y,B(y)u)\in\mathcal R.
\end{equation}
Let \(\mathcal B\) be the projective reduced \(k\)-locus of \(S\) in the Grassmannian, and let \(\mathcal I\) be the reduced closure of the locus of \((y,S)\) in \(C\times\mathcal B\). The vector--subspace incidence is closed, so every pair in \(\mathcal I\) is incident. Projection to \(C\) is proper, dominant and generically finite. After restricting to a smooth dense open of \(C\), it is finite flat of positive degree. Here finiteness follows by removing the image of the non-quasi-finite locus of a proper morphism, and flatness is generic flatness \cite[Tag 0529]{Stacks}.

Over an algebraically closed field \(\Omega\) containing the data, smoothness gives an arc
\[
 y(\tau)=y+\tau v+O(\tau^2)
\]
in this open. Pull back \(\mathcal I\) to \(\Spec\Omega[[\tau]]\). Flat going down puts the specified special point \((y,S)\) on a component dominating the trait \cite[Tag 00HS]{Stacks}. Equivalently the finite flat algebra is torsion-free over the discrete valuation ring. Normalize the reduction of this component and choose a point over \((y,S)\). The normalization is finite because \(\Omega[[\tau]]\) is excellent. Its local ring is a complete discrete valuation ring with residue field \(\Omega\), after a finite extension of the fraction field. This gives a lifted arc \((y(\tau),S(\tau))\). The special fibre can be nonreduced, and the field extension can be inseparable.

Near \(S\), write a varying space \(S'\) as the graph of \(A(S')\colon S\to V_E/S\). Take the Grassmannian limit of the graphs of \(\tau^{-1}A(S(\tau))\) and call it \(\mathcal R\). If \(y(\tau)=(a(\tau),b(\tau))\) in the splitting, then
\[
 (a(\tau),b(\tau)/\tau)\longrightarrow(y,\pi v).
\]
This vector belongs to the scaled graph. Properness of the Grassmannian and closedness of incidence give the last assertion of \eqref{eq:tan-relation}. The denominator is the original \(\tau\), even when it is a higher power of a uniformizer in the lifted trait. The limit may have a vertical part.

For its parameter bound, take over \(E\) the reduced closure of
\[
 \{(\lambda,\operatorname{graph}(\lambda^{-1}A(S')))
       \mid \lambda\ne0,\ S'\in\mathcal B_E\text{ in the chart}\}
\]
in the product of the affine line and the Grassmannian. This closure is integral of dimension at most \(\ell+1\). Its coordinate \(\lambda\) is nonzero generically. Every component of its fibre over zero therefore has dimension at most \(\ell\). That fibre contains \((0,\mathcal R)\), proving the parameter bound in \eqref{eq:tan-relation}. This bounds the code of the limit itself, without counting coefficients of an arc.

Now set \(E'=\overline{E(\mathcal R,u)}\) and let \(L'=\operatorname{loc}(y/E')\). We have \(L'\subseteq L\subseteq S\) since \(S\) is defined over \(E\). The code of \(\mathcal R\) costs at most \(\ell\) parameters over \(E\), and the entries of \(u\) at most \(e\) more. Thus
\[
 \dim L'\ge r-2\ell-e.
\]
Both \(L\) and \(L'\) are smooth at their generic point \(y\). With \(\mathcal R,u\) fixed, the relation \((z,B(z)u)\in\mathcal R\) holds near \(y\) on \(L'\). Its differential gives
\[
 (w,D(u)w)\in\mathcal R\qquad(w\in T_yL').
\]
Consequently the kernel of the second projection on \(\mathcal R\) has dimension at least \(\dim L'-\rank(D(u)|_{T_yL'})\), and hence at least \(r-2\ell-e-\rank D(u)\). A negative lower bound is harmless. Its image \(W\), defined over \(E(\mathcal R)\), has dimension at most \(2\ell+e-\gamma+\rank D(u)\). Since \(B(y)u\in W\), adjoining the code of \(\mathcal R\) and then this vector costs at most
\[
 \ell+\dim W\le3\ell+e-\gamma+\rank D(u).
\]
This proves \eqref{eq:tan-limit}, including \(e=0\).
\end{proof}

\begin{example}[A vertical direction]\label{ex:vertical}
In characteristic \(p\), let \(N\) be a positive power of \(p\) with
\(N>1\). Vary the graph of \(\diag(t^N,t)\) by replacing \(t\) with
\(t+h\). Relative to the original graph the new matrix is
\(\diag(h^N,h)\). Dividing by \(\tau=h^N\) gives
\(\diag(1,h^{1-N})\). Its graph has a frame
\[
     (1,0,1,0),\qquad (0,h^{N-1},0,1)
\]
that stays independent at \(h=0\). The limit contains the vertical
line through \((0,0,0,1)\). Thus a limit of graphs retains information
even when the scaled matrices have no finite limit.
\end{example}

\subsection{Vanishing along linear spaces}

We next convert an intersection inequality for subspaces into an inequality for the order of a polynomial. The argument uses real weights on monomials and works in every field characteristic.

\begin{lemma}\label{lem:tan-order}
Let \(A\) be a finite-dimensional vector space over an algebraically closed field, let \(K_i\subseteq A\) be finitely many subspaces, and give them nonnegative weights summing to one. Suppose that for every \(U\subseteq A^*\),
\[
 \mathbb E_i\dim(K_i^\perp\cap U)\le\rho\dim U.
\]
For a nonzero homogeneous polynomial \(P\) of degree \(g\) on \(A\), let \(\ord_{K_i}P\) be the largest \(j\) for which \(P\) belongs to the \(j\)-th power of the linear ideal of \(K_i\). Then
\[
 \mathbb E_i\ord_{K_i}P\le\rho g.
\]
\end{lemma}

\begin{proof}
The assertion is immediate for \(g=0\). A weighted flag on \(A^*\) assigns real weights to a basis adapted to the flag. Define \(w_\xi(P)\) as the least weight of an occurring monomial, counting weights additively. This depends only on the weighted flag. Indeed each change between adapted bases replaces a variable by a combination of variables of at least its weight. This preserves every lower bound on monomial weights in both directions. The flag with weight one on \(K_i^\perp\) and zero on a complement has weight \(\ord_{K_i}P\).

Maximize \(w_\xi(P)\) over all bases and all unit Euclidean weight lists. Only finitely many monomial supports are possible. For each occurring support, its occurrence is a constructible condition on a basis, and the continuous minimum of its finitely many monomial weights attains a maximum on the unit sphere. Thus a maximum \(h\) is attained. Scalar extension gives no new supports because a nonempty constructible set over an algebraically closed field has a point over that field. Constant positive weights show \(h>0\). The maximizing list \(\xi\) is nonnegative. Replacing negative entries by zero cannot decrease the minimum, decreases the norm strictly, and subsequent normalization would increase a positive minimum.

Any two flags admit a common adapted basis. One obtains it by taking successive complements in the intersections of their increasing subspaces to the sums of the preceding intersections. In such a basis, for any weighted flag \(\eta\) and sufficiently small \(t>0\),
\[
 h+t w_\eta(P)\le w_{\xi+t\eta}(P)\le h\|\xi+t\eta\|.
\]
The first inequality is the minimum-of-sums inequality for monomial weights. The second is maximality after normalization. Taking the right derivative at zero gives
\[
 w_\eta(P)\le h\langle\xi,\eta\rangle.
\]
Here the scalar product uses the two weight lists in the common adapted basis. Use the constant lists with entries one and minus one. Homogeneity then gives \(g=h\sum_j\xi_j\).

For the flag of \(K_i^\perp\), the scalar product is the sum of the weights induced by \(\xi\) on \(K_i^\perp\). Express this sum as the bottom weight times \(\dim K_i^\perp\), plus the nonnegative successive weight differences times dimensions of intersections with the upper subspaces of the \(\xi\)-flag. The hypothesis bounds its expectation by \(\rho\sum_j\xi_j\). The previous inequality, followed by \(g=h\sum_j\xi_j\), proves the result.
\end{proof}

\subsection{An invariant space through the marked point}

We next show how much concentration a single moving space forces.
Let \(C\) now denote the affine cone of \(Y\) in
Theorem~\ref{thm:tangent}, so \(r=d+1\).
Use the notation of Lemma~\ref{lem:tan-limit} for a generic
\(y\in C\) and a linear space \(S\) through \(y\).

\begin{lemma}\label{lem:tan-space}
Assume the rational point hypotheses of Theorem~\ref{thm:tangent}.
If \(S\) has code algebraic over \(k(y)\), then
\[
          c\le 2+19\ell-7\gamma,\qquad
          \ell=h_k(S),\quad\gamma=r-\dim S.
\]
\end{lemma}

\begin{proof}
The locus \(L\) of \(y\) over \(E=\overline{k(S)}\) lies in
\(S\cap C\) and has dimension \(r-\ell\). Its tangent space at its
generic point lies in \(S\cap T\), where \(T=T_yC\). Thus
\[
  \gamma\le e=\dim T-\dim(S\cap T)\le\ell,\qquad
  \dim S-\dim(S\cap T)=e-\gamma .
\]
Take the distinct conjugates \(S_i\) of \(S\) under automorphisms
of \(\overline{F(y)}\) fixing \(F(y)\), with equal weights. The list
is finite since the code of \(S\) is algebraic over \(k(y)\) and \(k/F\) is algebraic. Every \(S_i\) contains \(y\).
The dimensions above and \(\ell\) are unchanged, because the
automorphisms preserve \(k\) and \(T\).

For \(J\subseteq T\), set \(f(J)=\mathbb E_i\dim(J\cap S_i)\). Choose the largest maximizer \(A\) of
\[
 f(J)-\tfrac23\dim J.
\]
There are finitely many objective values. The intersection-dimension function is supermodular, so sums and intersections of maximizers are again maximizers. A maximizer of largest dimension therefore contains every maximizer, proving existence and uniqueness of the indicated choice. Adding the line through \(y\) would strictly improve the objective if that line were absent, so \(y\in A\). Put \(a=\dim A\) and \(K_i=A\cap S_i\). Comparing with \(T\) gives
\begin{equation}\label{eq:tan-a}
 a\ge r-3e.
\end{equation}
Indeed the objective at \(T\) is \(r/3-e\), whereas its value at \(A\) is at most \(a/3\). Comparing with each \(J\subseteq A\) gives
\[
 \mathbb E_i\dim((K_i+J)/J)\ge\tfrac23(a-\dim J).
\]
Dualizing, with \(U=J^\perp\), yields the hypothesis of Lemma~\ref{lem:tan-order} for \(\rho=1/3\). Therefore every nonzero homogeneous polynomial of degree \(m\) on \(A\) satisfies
\begin{equation}\label{eq:tan-order}
 \mathbb E_i\ord_{K_i}P\le m/3.
\end{equation}
We may work over \(\overline{F(y)}\) in choosing \(A\). All possible
lists of intersection dimensions are given by constructible conditions
on Grassmannians, so a further algebraically closed extension changes
neither the maximum nor its unique largest maximizer.
Uniqueness also makes \(A\) invariant under every automorphism fixing \(F(y)\). Its normalized code consequently belongs to the purely inseparable closure of \(F(y)\). This assertion is about algebraic codes over that field, with all the conjugates taken in its algebraic closure.

Apply Lemma~\ref{lem:tan-limit} to the original \(S\). Normalize the frame by choosing a coordinate projection
\(\lambda\colon V_E/S\to E^e\) invertible on \(\pi T\), and replacing \(B(z)\)
by \(B(z)(\lambda B(z))^{-1}\) on a smaller open. Then
\(\lambda B(z)=I_e\). In particular every \(D(u)\) takes values in
\(\ker\lambda\), which maps injectively to \((V_E/S)/\pi T\).

For \(v\in T\), let \(u(v)\) be the unique vector satisfying
\(B(y)u(v)=\pi v\). We claim that
\begin{equation}\label{eq:tan-rank}
 \rank D(u(v))\le\ell+e-\gamma\qquad(v\in K_i).
\end{equation}
Fix \(i\). Over \(E_i=\overline{E(S_i)}\) take the reduced locus
\(L_i\) of \(y\). The tangent space \(T_yL_i\) has codimension at most
\(\ell\) in \(T_yL\), since adjoining \(S_i\) costs at most \(\ell\) parameters
and \(y\) is smooth on both loci. Consider the kernel of \(B(z)\)
modulo \(\pi S_i\) on \(L_i\). The matrix has constant rank on an
open containing \(y\), by genericity over \(E_i\). Its kernel is
therefore a vector bundle there.

If \(v\in K_i\), the vector \(u(v)\) belongs to this kernel at \(y\).
Extend it to a local regular section \(u(z)\), using a local basis
and extending the ground field for the coefficients if necessary.
Differentiation of \(B(z)u(z)\in\pi S_i\) gives
\[
 D(u(v))w+B(y)d_yu(w)\in\pi S_i
                   \qquad(w\in T_yL_i).
\]
The second summand disappears modulo \(\pi T\). The image of
\(S_i\) modulo \(S+T\) has dimension at most \(e-\gamma\),
by the dimension formula at the start of the proof.
Injectivity on \(\ker\lambda\) bounds the rank on \(T_yL_i\)
by \(e-\gamma\). The remaining directions cost at most \(\ell\).
This proves \eqref{eq:tan-rank}. Varying the section allows us to
take the locus over \(E_i\) without first adjoining \(u(v)\).

The map \(v\mapsto D(u(v))\) is linear. Write \(m\) for its maximum
rank on \(A\) and \(b=\ell+e-\gamma\). If \(m>b\), take a nonzero
\(m\)-minor \(P\), homogeneous of degree \(m\) on \(A\). Expand in
columns after splitting the variables into a vector of \(K_i\) and
a complementary vector. A term using more than \(b\) columns of the
matrix on the \(K_i\)-vector vanishes. Thus \(\ord_{K_i}P\ge m-b\)
for every \(i\). It follows from \eqref{eq:tan-order} that
\(m-b\le m/3\). In all cases
\[
                        m\le\tfrac32(\ell+e-\gamma).
\]

Take \(v\) generic in \(A\) over \(\overline{k(y)}\), and let
\(Z=\operatorname{loc}(v/k)\) have dimension \(R\).
Lemma~\ref{lem:tan-limit} bounds \(h_E(\pi v)\) by
\(3\ell+e-\gamma+m\). Specifying \(S\) costs \(\ell\) parameters.
Lifting \(\pi v\) in the fixed splitting costs at most \(r-\gamma\)
more. Hence
\begin{equation}\label{eq:tan-R}
 R-r\le 4\ell+e-2\gamma+m
          \le \tfrac12(11\ell+5e-7\gamma).
\end{equation}

Since \(v\) is generic in \(A\) over \(\overline{k(y)}\), every polynomial over \(k\) vanishing at \(v\) vanishes on all of \(A\). Hence \(A\subseteq Z\) after base change, and \(y\in Z\). As \(y\) is generic on \(C\) over \(k\), we have \(C\subseteq Z\) and \(R\ge r\).

The variety \(Z\) descends to \(F\). To check this carefully, geometric integrality of \(C/F\) allows every automorphism of \(k/F\) to extend to \(k(y)\) while fixing \(y\), and then to its algebraic closure. The purely inseparable prescription of \(A\) makes that extension preserve \(A\). Testing equations on \(A\) therefore makes the ideal of \(Z\) invariant under \(\Gal(k/F)\). In each finite-dimensional space of polynomials of total degree at most \(h\), put the equations into reduced row echelon form in the fixed monomial basis. Uniqueness makes every matrix entry invariant. Since \(F\) is perfect, the fixed field in \(k\) is \(F\). These equation spaces are thus defined over \(F\). Their union defines the required geometrically integral \(F\)-model of \(Z\).

\subsection{Rational covering}

Choose \(a\) affine linear equations over \(F\) whose common zero set \(H\) meets \(A\) at a unique point \(v_0\), with \(v_0\) smooth on \(Z\), and such that
\begin{equation}\label{eq:tan-section}
 \dim(Z\cap H)\le R-a.
\end{equation}
Here is the simultaneous choice. On the parameter space of affine equations, invertibility of the restriction to \(A\) is open and nonempty. Once the linear parts are independent on \(A\), varying the right hand sides makes the solution generic in \(A\). The smooth locus of \(Z\) meets \(A\) densely, since the vector used to define \(Z\) is generic in both. Smoothness of the solution is therefore another nonempty open condition. For \eqref{eq:tan-section}, embed \(Z\) in \(\PP(V\oplus k)\) and use its projective closure \(\overline Z\). General \(a\) hyperplanes cut \(\overline Z\) to dimension \(R-a\). The projective universal intersection is proper over the parameter space, so the condition of having dimension at most \(R-a\) is open \cite[Tag 0D4I]{Stacks}. Restrict this nonempty open to affine hyperplanes. This proves the needed open condition without assuming upper semicontinuity for arbitrary affine fibres. We have \(1\le a\le R\) since \(0\ne y\in A\subseteq Z\). The finitely many open requirements meet, and density of tuples over the infinite field \(F\), even over the larger coefficient field, permits the choice over \(F\).

Solving the nonsingular linear system on \(A\) shows that \(v_0\) is purely inseparable over \(F(y)\). Also
\begin{equation}\label{eq:tan-cover}
 y\in A\subseteq T_{v_0}Z,\qquad
 \dim T_{v_0}Z=R,\qquad h_k(v_0)\le R-a.
\end{equation}
The tangent inclusion follows by differentiating lines on \(A\) through \(v_0\). The last inequality follows from the fixed section \eqref{eq:tan-section}.

We spell out the transfer of these relations to finite fields. Write \(n_V=\dim V\), and choose generators \(g_1,\ldots,g_h\in F[X_1,\ldots,X_{n_V}]\) of the ideal of \(Z\). Choose a nonzero \((n_V-R)\)-minor \(\delta\) of their Jacobian at \(v_0\), with the empty minor interpreted as one. Write the equations of \(H\) as \(MX=t\). In characteristic \(\wp>0\), a single power \(P=\wp^f\) makes
\[
 \Phi(y)=v_0^{[P]}
\]
a tuple of rational functions over \(F\). In characteristic zero take \(P=1\). All statements are restricted to a fixed dense open of \(C\) on which all denominators are nonzero and the chosen Jacobian minor, with coefficients raised to the \(P\)-th power, is nonzero at \(\Phi(y)\).

For a polynomial \(g\), let \(g^{(P)}\) denote the polynomial obtained by raising its coefficients to the \(P\)-th power. The equations and the tangent inclusion in \eqref{eq:tan-cover} give identities on this open
\begin{align*}
 g_i^{(P)}(\Phi(y))&=0, & M^{(P)}\Phi(y)&=t^{[P]},\\
 \sum_{j=1}^{n_V}(\partial_jg_i)^{(P)}(\Phi(y))y_j^P&=0,
 &\delta^{(P)}(\Phi(y))&\ne0.
\end{align*}
These are powers of the values of the original equations and Jacobian entries. In particular we do not differentiate the powered defining equations. Clearing denominators gives finitely many polynomial identities modulo the ideal of \(C\), and a nonvanishing condition. All larger Jacobian minors vanish on \(Z\). These identities, ideal memberships and nonvanishing conditions spread in the fixed presentation to a member of \(\mathcal U\). If \(F\) has characteristic zero, the same rational identities with \(P=1\) spread to the factors without requiring them to have characteristic zero.

For a rational point \(y_i\) in the resulting open, perfection of \(\F_{q_i}\) gives a unique rational vector \(w\) with \(w^{[P]}=\Phi_i(y_i)\). Taking \(P\)-th roots in the identities proves
\[
 w\in Z_i\cap H_i,\qquad y_i\in\ker J_{Z_i}(w),\qquad
 \dim\ker J_{Z_i}(w)=R.
\]
The chosen minor gives the upper rank bound on this kernel and the vanishing larger minors give equality. Dimension bounds for the fixed section in \eqref{eq:tan-section} and for the discarded closed subset of \(C\) also spread. Fixed-degree point estimates give \(O(q_i^{R-a})\) possibilities for \(w\), and \(O(q_i^{r-1})\) points outside the open in \(C_i\). These elementary upper estimates follow, for example, by a finite collection of linear projections and the degree bound on finite fibres. The estimates involve only the fixed equations and require no lower point estimate for an arbitrary auxiliary variety.

Take every nonzero rational lift of each point of \(G_i\). There are \(\gg q_i^r\) such lifts, and deleting the exceptional closed set leaves that order unchanged. They are covered by \(O(q_i^{R-a})\) rational vector spaces of rank \(R\), namely the kernels just constructed. By \eqref{eq:tan-concentration}, each covers at most
\[
 O(q_i^2+q_i^{R-c+2})
\]
lifts. Since \(R\ge r=d+1>c\), comparing exponents yields
\[
 r\le R-a+R-c+2.
\]
Combining this with \eqref{eq:tan-a} and \eqref{eq:tan-R}, we obtain
\[
 c\le2+2(R-r)+(r-a)
   \le2+11\ell+8e-7\gamma\le 2+19\ell-7\gamma.
\]
\end{proof}

\subsection{From a subvariety to a linear space}

\begin{proof}[Proof of Theorem~\ref{thm:tangent}]
We first explain how to use a space \(S\) that need not be algebraic
over \(k(y)\). Here \(y\) is generic on \(C\) over \(k\), the space
contains \(y\), and we know
\[
                   h_{k(S)}(y)\ge r-H .
\]
Write \(p=h_k(S)\). Close the \(k\)-locus of \((y,S)\) in
\(C\) times the Grassmannian. The fibre over \(y\) is projective,
nonempty and of dimension
\[
               f=p+h_{k(S)}(y)-r\ge p-H .
\]
Cut this fibre by \(f\) general hyperplanes in the Pl\"ucker embedding.
Require also that they cut the \(p\)-dimensional projective locus
of \(S\) properly. The two open conditions meet, and we can choose
the hyperplanes over \(k\), since tuples over an infinite field are
Zariski dense even over an extension. The first cut is finite and
nonempty. Any of its points \(S'\) is algebraic over \(k(y)\), still
contains \(y\) by closedness of incidence, and satisfies
\[
                 h_k(S')\le p-f\le H,\qquad \dim S'=\dim S.
\]
Lemma~\ref{lem:tan-space} now gives
\begin{equation}\label{eq:tan-cut-space}
              c\le 2+19H-7(r-\dim S).
\end{equation}

Choose an algebraically closed field of definition of \(Y_0\)
containing \(k\). First take \(S\) to be the vector span of the
cone of \(Y_0\), and \(y\) generic on this cone over the chosen field.
Then \(y\) is generic on \(C\) over \(k\), since \(Y_0\) contains
a general point of \(Y\). We can take \(H=\delta\) and
\(r-\dim S=\delta-\nu\) in \eqref{eq:tan-cut-space}. This proves
the bound with \(7\nu\).

For the degree bound put \(d_0=\dim Y_0\). If \(d_0=0\), the result
follows from \(c\le d\). Otherwise take \([z]\) generic on \(Y_0\)
over the chosen field, and let \(S\) be the tangent space to the
affine cone of \(Y_0\) at a nonzero lift \(z\), translated to the
origin. Thus \(\dim S=r-\delta\). Write
\[
              d_0-b=\dim_{[z]}(Y_0\cap\PP(S)).
\]
We claim that \(2^b\le\deg Y_0\). Choose \(b\) general hyperplanes
containing \(\PP(S)\), then \(d_0-b\) general hyperplanes through
\([z]\). The first group cuts down to the local dimension of the
tangent section, since it can avoid each component outside the common
base at each step. The second group isolates \([z]\). The first \(b\)
equations have zero linear part in the smooth local ring of \(Y_0\)
at \([z]\), so Lemma~\ref{lem:local} gives length at least \(2^b\).

For the upper bound on this length, allow all the hyperplanes to
vary freely. The universal intersection is a product of projective
bundles over \(Y_0\), smooth near our point. It is generically finite
of degree \(\deg Y_0\) over the hyperplane parameters, since a
general linear section avoids the singular locus and has this length.
At the isolated point the completed local ring is finite over the
completed parameter ring by completeness and Nakayama's lemma.
It is free because the parameters form a system of parameters in
a regular local ring. To bound the rank, restrict the incidence to
an affine neighbourhood of this point and base change to the
completed parameter ring. The resulting algebra surjects onto the
completed local factor, first on the special fibre by isolation,
then by Nakayama. The fraction field of the completed parameter
ring lies over the generic point. Tensoring with this field bounds
the rank by \(\deg Y_0\), even if other parts of the special fibre
are not isolated. Thus \(b\le m_0\).

Choose a reduced irreducible component of dimension \(d_0-b\)
through \([z]\) in the projective tangent section. Take \(y\)
generic on its cone over the algebraic closure of the data including
\(z\). The cone contains \(z\) and all its scalar multiples, so \(y\) is generic on \(C\) over \(k\). Since
\(h_{k(S)}(y)\ge r-\delta-b\), we may use \(H=\delta+b\) in
\eqref{eq:tan-cut-space}. This gives \(c\le 2+12\delta+19b\),
as required.
\end{proof}

\section{Large images of the normal map}\label{sec:large}

A large normal image allows us to cut out many hyperplanes whose inverse
images are irreducible. The rows containing one such inverse image can
also contain other components. The degree bound limits the variation of
these other components. Once they are fixed, the row sections occupy a
small linear space. Theorem~\ref{thm:tangent} then applies.

We keep the normal notation of Section~\ref{sec:isolation}. In particular,
$K=\overline{\kappa(p)}$, $n=s-1$, $V=T_pP$, and
$\alpha:Q\to\PP(V^*)$ has image closure $Y$ of dimension $\mu$.
Transcendence degrees in this section refer to the indicated algebraically
closed field, and finite extensions used to label components do not
change them.

\begin{proposition}\label{prop:large}
Suppose that $\mu\ge3M+3$. Then
\[
                         s\le2+38M.
\]
\end{proposition}

We first establish an incidence statement that also applies to families
unrelated to linear cuts of the normal image.

\begin{lemma}\label{lem:overlap}
Let $L\supset K$ be algebraically closed and let $B\subset P_L$ be an
integral reduced variety of dimension $\ell$. Suppose that a general row
$z$ of $B$ differs from $p$. Choose, after a finite extension of $L(B)$,
a labelled list $J_1,\ldots,J_k$ of reduced geometric components of
$\Delta_z|_Q$, where $0\le k\le\ell$ and repetitions are allowed.
Assume that the joint codes of every $j$ positions have transcendence
degree at least $j$ over $L$. Choose independently, over the labelled
row, a general $x_i\in J_i$ for $i\le k$, off the other distinct components,
and $\ell-k$ general points of $\Delta_z\subset X$.
Then the resulting column tuple is general in $Q^k\times X^{\ell-k}$.
Moreover, $z$ is isolated on $B$ by its $\ell$ incidence equations.
\end{lemma}
\begin{proof}
Distinct rows have distinct integral divisors on $X$, by separation in
Proposition~\ref{prop:model}. In particular $Q$ is not contained in
$\Delta_z$ for a general $z$ as above. The restrictions in the statement
are therefore effective Cartier divisors on the smooth $n$-fold $Q$.
Enlarge the finite extension of $L(B)$ to label \emph{all distinct}
reduced geometric components of the restriction. Record separately the
$k$ designated indices, with repetitions. Spread the full list on a
finite integral cover of a smooth open of $B$. After shrinking, the
cover is finite flat, each component family has geometrically integral
fibres and their union is the full support. For the last assertion,
the constructible image of the difference misses the generic point.
At each designated position we avoid every other distinct support,
including those never designated. Purely inseparable extensions are
allowed. Only the designated indices enter the dimension count.

The chosen incidence family is integral over its general labelled row.
Its dimension, and the dimension of its target, are both
\[
                  \beta=\ell+k(n-1)+(\ell-k)n
                         =\ell n+\ell-k.
\]
Write $\mathbf x$ for the column tuple. Take two independent general
lifts of its type over the algebraic closure of $L(\mathbf x)$.
Their joint dimension is $2\beta-\dim_L\mathbf x$. If their rows coincide,
the labels are algebraic and this dimension is at most $\beta$.
Otherwise let $j$ of the first $k$ positions have equal component codes
on the two lifts. The pair of labelled rows then has dimension at most
$2\ell-j$. Indeed the common tuple of codes has dimension at least $j$,
and the dimension inequality for two tuples with common algebraic data
subtracts at least that amount. Distinct reduced integral divisors on
$Q$ meet in dimension at most $n-2$. Distinct row divisors on $X$ meet
in dimension at most $s-2=n-1$. Consequently
\[
\begin{split}
 2\beta-\dim_L\mathbf x
 &\le2\ell-j+j(n-1)+(k-j)(n-2)+(\ell-k)(n-1)\\
 &=\beta.
\end{split}
\]
Thus $\dim_L\mathbf x=\beta$, proving dominance and generic finiteness.
The calculation includes $k=0$.

At the chosen point of the cover each selected column avoids the other
components of its row restriction. Locally, therefore, the full incidence
has the same support as the prescribed-component incidence. The latter
has a unique component dominating the labelled row, since its generic
fibre is geometrically integral. Remove the images of its vertical
components. Generic finiteness now makes the full incidence fibre
zero-dimensional at the chosen point. A positive-dimensional germ of
that fibre on $B$ would lift through the chosen point of the finite flat
cover. Flat going-down, applied after base change to the fibre, prevents
its dimension from decreasing. This proves isolation downstairs.
\end{proof}

\subsection{Linear cuts and the hyperplane they detect}

For $M+1\le h\le2M+2$, choose a general vector subspace
$W\subset V$ of dimension $h$, and put $r=s-h$. Define
\[
 \Pi=\PP(W^\perp),\qquad Z=\alpha^{-1}(\Pi)_{\mathrm{red}},\qquad
 B(W)=\{z\in P:Z\subset\Delta_z\}.
\]
The last locus is the reduced common base of the columns in $Z$.
Its construction is constructible in the parameters and its fibres are
closed, by elimination applied to the incidence condition.

The general section $Y\cap\Pi$ is integral of dimension $\mu-h$ and
spans $\Pi$. Here is the span assertion explicitly. At one cutting step,
if another linear form vanishes on the general integral hyperplane
section, divide it by the cutting form on the normalization of the
previous projective section. The general cut avoids containing any
boundary prime outside its smooth locus. The quotient has no divisorial
poles, so normality and projectivity make it constant. Induction proves
the assertion. Bertini irreducibility for a morphism gives integral
reduced support for $Z$, of dimension $n-h$. It applies successively
because the image dimension remains at least two and the nonempty
fibres have equal dimension, as in~\cite[Theorem~1.5]{PS}. No separability of
$\alpha$ is required. Here we use the equidimensional open of
Section~\ref{sec:isolation}. The assumption on $\mu$ ensures
$\mu>h+M$ throughout the range of cuts.

For $[v]\in\PP(W)$ write
\[
                        H_v=\alpha^{-1}(v^\perp)_{\mathrm{red}}.
\]
Every such locus is a nonempty irreducible divisor on $Q$. Indeed the
exceptional hyperplanes for irreducibility have dimension at most
$s-\mu$ by \cite[Theorem~1.5]{PS}. The general parameter plane
$\PP(W)$ misses their closure since $h<\mu$. The empty inverse image
belongs to that exceptional locus as well. Nondegeneracy makes every
remaining inverse image a proper Cartier section before taking its
reduced support. Equidimensionality gives its dimension. We make no
assertion that the scheme inverse image is reduced.

Let $\ell$ be the largest local component dimension of $B(W)$ at $p$.
The normals along $Z$ span $W^\perp$, so the tangent space to the
common base at $p$ is contained in $W$. We claim
\begin{equation}\label{eq:lg-base}
                            h-M\le\ell\le h.
\end{equation}
For the lower bound choose $s-\ell$ columns of $Z$ cutting the local
base down to dimension $\ell$, and then $\ell$ ordinary incident columns
isolating $p$. At each stage a general column cuts all the finitely many
unwanted components, since none lies in the common base. The rank of
the resulting equations is at most $r+\ell$. Lemmas~\ref{lem:local}
and~\ref{lem:length} give $2^{h-\ell}\le D$, as required.

We next show that a sufficiently general row in the base singles out
one hyperplane. Suppose that $z\ne p$ lies in $B(W)$ and
$\dim_{K(W)}z\ge h-M$. Grassmannian dimension gives
\begin{equation}\label{eq:lg-plane}
 \dim_{K(z)}\Pi\ge rh+h-M-s
       =r(h-1)-M>r(h-2)+s-\mu.
\end{equation}
Let $\mathcal F$ be the closure in $Y$ of the constructible locus of
points whose whole nonempty $\alpha$-fibre lies in $\Delta_z$.
It contains $Y\cap\Pi$ and has dimension at most $\mu-1$.
Otherwise equidimensionality and constructibility would give
$Q\subset\Delta_z$, contrary to separation.
In fact no closed subset of $Y$ defined over $\overline{K(z)}$ and
of dimension at most $\mu-2$ contains $Y\cap\Pi$. Otherwise choose
$r$ independent general points of this section spanning $\Pi$.
Counting them first in that subset and then over $\Pi$ would give
$\dim_{K(z)}\Pi\le r(\mu-2)-r(\mu-h)=r(h-2)$, contrary
to~\eqref{eq:lg-plane}.

Choose a component $\mathcal F_1$ of $\mathcal F$ containing $Y\cap\Pi$.
It is defined over $\overline{K(z)}$. Applying the preceding observation
first to this component and then to its singular locus gives
$\dim\mathcal F_1=\mu-1$ and smoothness of $\mathcal F_1$ at a general
point of $Y\cap\Pi$. This point is also smooth on $Y$ by generality
of the section over $K$.

Suppose that $\mathcal F_1$ spans $\PP(V^*)$.
At a general point of $Y\cap\Pi$ its tangent lies in that of
$\mathcal F_1$. Transversality of the general embedded section in $Y$
provides a hyperplane containing both $\Pi$ and the tangent of
$\mathcal F_1$. For a fixed first point this hyperplane has at most
$s-1-\mu$ parameters. It cuts $\mathcal F_1$ properly. Choosing the
remaining $r-1$ spanning points in that cut gives
\[
 \dim_{K(z)}\Pi\le(\mu-1)+(s-1-\mu)
                 +(r-1)(\mu-2)-r(\mu-h)
                  =r(h-2)+s-\mu,
\]
again impossible. If $\mathcal F_1$ spans a space of codimension at
least two, its containing planes have at most $r(h-2)$ parameters.
The only remaining possibility is that it spans a hyperplane $v^\perp$.
Since the section spans $\Pi$, we have $[v]\in\PP(W)$.
A dense part of $\mathcal F_1$ satisfies the whole-fibre condition.
Its inverse image is dense in the irreducible divisor $H_v$, proving
\begin{equation}\label{eq:lg-detect}
                              H_v\subset\Delta_z.
\end{equation}
Conversely, the image closure of any divisor satisfying
\eqref{eq:lg-detect} is a component of $\mathcal F$ of dimension
$\mu-1$ containing $Y\cap\Pi$, since $Z\subset H_v$.
Its span cannot have codimension at least two by the same parameter
count. Hence it spans $v^\perp$, so the hyperplane itself is
algebraic over $K(z)$. Two of them would confine $\Pi$ to a fixed codimension-two
space over $\overline{K(z)}$, contradicting \eqref{eq:lg-plane}.
The point $[v]$ is therefore unique and algebraic over $K(z)$.

\subsection{Variation along a flag}

Put $k=M+1$, $h=2k$, $r=s-2k$, and $r_0=s-k$. Choose a general flag
$W_0\subset W$ with dimensions $k$ and $2k$. Take a largest component
through $p$ of $B(W_0)$, of dimension $\ell_0\ge1$, and a general point
$z_0$ on it, independently of the enlargement to $W$.
Its detected point $v_0$ belongs to $\PP(W_0)$ and is algebraic over
$K(z_0)$. Counting $k$-planes through that point gives
\begin{equation}\label{eq:lg-vzero}
                              \dim_K v_0\ge r_0.
\end{equation}
The smaller base lies in the larger base. Since $W_0\subset W$
contains $v_0$, forgetting it from the flag costs at most $(k-1)k$
parameters. Hence
\[
 \dim_{K(W)}z_0
 \ge kr_0+\ell_0+kr-(k-1)k-2kr
   =\ell_0+k\ge h-M.
\]
Choose a component $B$ of $B(W)$ containing $z_0$. Generality of the
enlargement keeps $z_0$ general in the smaller component, so $B$ contains
that component and $p$. Write $\ell=\dim B$. Then $\ell\ge h-M$ by
the count for $z_0$ over $K(W)$, and $\ell\le h$ by \eqref{eq:lg-base}.
For a general $z\in B$, let $v$ be its detected point.
The row $z$ is general in $P$ over $\kappa$. Indeed a closed subset
over $\kappa$ containing it would contain $B$ and hence the general row
$p$.

The relation $H_u\subset\Delta_y$ is closed in $(y,u)$.
To justify specialization here, the universal hyperplane pullback on
$Q$ is a relative effective Cartier divisor. Its equation is injective
on every fibre of the ambient product by nondegeneracy. The local
criterion for flatness makes that divisor flat over the hyperplane
space, and it is of finite presentation. Thus the open part where
$(y,x)\notin\Delta$ has open image after adjoining $y$
\cite[Tags~00MF and~01UA]{Stacks}. Its complement is the asserted closed
relation. Properness of $B\times\PP(W)\to B$ now specializes the
closure of $(z,v)$ to a point over $z_0$. Uniqueness forces that point
to be $v_0$. Consequently
\begin{equation}\label{eq:lg-vdim}
                              e:=\dim_Kv\ge r_0.
\end{equation}

Let $E$ be the $K$-locus of $(z,v)$ and write $d=\dim E=\dim_Kz$.
Since $W$ contains $v$, dimension counting gives
$hr+\ell\le d+(h-1)r$, so $d\ge\ell+r$.
Conversely cut $E$ by $u\in\PP(W)$. This imposes $r$ linear
equations. On the open where $E\to P$ is quasi-finite its image lies
in $B(W)$, whose local dimension at $z$ is $\ell$. The height bound
therefore gives $d-r\le\ell$. Thus
\begin{equation}\label{eq:lg-rowdim}
                         d=\ell+r\ge s-M.
\end{equation}
Equality says that $W$ is a general $h$-plane through $v$ over
$\overline{K(z)}$.

For every finite tuple $C$ algebraic over $K(z)$ we have
\begin{equation}\label{eq:lg-conditioning}
                 \dim_{K(W)}C\ge\min(\dim_K C,k).
\end{equation}
Indeed put $g=\dim_KC$ and $g'=\dim_{K(C)}v$.
The $r$ general hyperplanes through $v$ cut its $g'$-dimensional locus
over $\overline{K(C)}$ to dimension at most $\max(0,g'-r)$.
Thus
\[
 \dim_{K(W)}C\ge g+g'-r-\max(0,g'-r)
                  \ge\min(g,e-r)\ge\min(g,k).
\]
Here $g+g'\ge e$ and \eqref{eq:lg-vdim} give the last two inequalities.
The code of $H_v$ determines $v$, because its image closure spans
$v^\perp$. In particular this code has at least $k$ parameters even
with $W$ fixed.

\subsection{Residual components and multiplicity}

At the general pair under discussion write the effective divisors on
$Q$ as
\begin{equation}\label{eq:lg-residual}
              \Delta_z|_Q=aH_v+R_z,\qquad
              \alpha^*(v^\perp)=mH_v,
\end{equation}
where $R_z$ does not contain $H_v$ and $a,m$ are positive integers.
We claim that
\begin{equation}\label{eq:lg-resdim}
                              \dim_K R_z\le M.
\end{equation}
The code here records all reduced component supports. Multiplicities
are discrete and add no transcendence degree.

Suppose instead that this dimension is at least $k$. By
\eqref{eq:lg-conditioning} the residual codes still have at least $k$
parameters over $\overline{K(W)}$. Choose $k$ algebraically independent
coefficient entries from them. At position $i$ choose either the
residual component supplying its entry or $H_v$. Each of the $2^k$
lists satisfies Lemma~\ref{lem:overlap}. A sublist using $H_v$ has at
least $k$ parameters, and a sublist without it has its chosen independent
entries. Since there are finitely many lists, one common general tuple
in $Q^k\times X^{\ell-k}$ has a general lift on $B$ for every list.
Their rows are distinct. At a position of disagreement one lift lies
on its intrinsic $H_v$ and the other avoids that component. Uniqueness
of $v$ for a fixed row makes coincidence impossible, regardless of
residual labelling.

These rows are isolated on $B$. At each of them $B$ is its sole local
component in the common base of $Z$ and is smooth of dimension $\ell$.
The first $\ell$ equations therefore leave a germ in $P$ of dimension
at most $s-\ell$. Add $s-\ell$ general columns from the irreducible
$Z$ to isolate all these rows simultaneously. No remaining
positive-dimensional germ lies in the common base, so each cut can
be made simultaneously at the finitely many rows. There are now $s$
columns and at least $2^k$ isolated common rows. Lemma~\ref{lem:length}
contradicts $D<2^k$. This proves \eqref{eq:lg-resdim}.

We record the multiplicity fact needed to compare linear ranks.

\begin{lemma}\label{lem:mult}
Let a prime divisor of coefficient one in a variety smooth over an
algebraically closed field dominate an integral parameter variety.
The coefficients of its geometric generic fibre, when that fibre is
a divisor in the corresponding smooth fibre of the ambient variety,
are powers of the characteristic. In characteristic zero they are one.
In \eqref{eq:lg-residual}, both $a$ and $m$ have this form.
\end{lemma}
\begin{proof}
For the first assertion pass to the function field of the parameters.
Separable extension preserves reducedness. After separable closure,
choose a finite purely inseparable extension over which each
reduced geometric component is defined and geometrically reduced.
The tensor product of the generic field of a component before this
extension with the extension field is an Artin local algebra. Its vector-space dimension is the extension
degree, and its residue degree is also a characteristic power. Their
quotient, the local length, is a characteristic power. This proves
the assertion, including characteristic zero.

For $a$, consider the total incidence divisor on the smooth open of
$B\times Q$, after fixing $W$. Its prime underlying the general
$H_v$ has coefficient one. Otherwise its equation is in the square
of that prime ideal and all its differentials vanish on a dense open
of the prime. Apply Lemma~\ref{lem:overlap} to the constant list $H_v$
and complete the resulting star with columns of $Z$ as above.
At each of its first $k$ columns the row differential vanishes on
$T_zB$. The final $s-\ell$ equations vanish identically on $B$.
The complete row rank is consequently at most
$(s-\ell)+(\ell-k)=s-k$. Lemmas~\ref{lem:local} and~\ref{lem:length}
would give $2^k\le D$. Distinct total primes cannot yield the same
geometric generic component, since contraction recovers the prime.
The first assertion therefore applies and proves the assertion for $a$.

For $m$, use the smooth locus of the $K$-locus of $v$, of dimension
$e$, as parameter space for the equation $\alpha(x)(v)=0$.
Its derivative in the parameter direction is nonzero at a general
point of $H_v$. Otherwise $\alpha(H_v)$ would lie in the annihilator
of the affine tangent space to the cone over that locus. This
annihilator has projective dimension $n-e-1\le M-1$, whereas
$\dim\overline{\alpha(H_v)}=\mu-1>M-1$.
The total divisor is reduced at this prime. Apply the first assertion
again to obtain the assertion for $m$.
\end{proof}

\subsection{Freezing the residual divisor}

Adjoin the code of $R_z$ to $K$ and take the algebraic closure. The
reduced locus $L$ of $z$ over this field has dimension $\ell'$ with
\begin{equation}\label{eq:lg-frozen}
                         \ell'\ge d-M\ge s-2M.
\end{equation}
The mixed class map $m_P:P\to A^\vee$, for
$A=\Alb_{\mathrm{rat}}(X)$, is the one in
\cite[\S8, equation~(8.1)]{I}. It is constant on $L$.
We give the detection argument since the field of definition of $L$
need not be the original constant field.
For independent general $z,z_1\in L$, the divisors
$m\Delta_z|_Q$ and $m\Delta_{z_1}|_Q$ are linearly equivalent by
\eqref{eq:lg-residual}. Thus $m(m_P(z)-m_P(z_1))$ restricts trivially
to $Q$. Intersect $Q$ with the neighbourhoods of $s-2$ further general
rows, independent of these data, and take the smooth projective
completion of the smooth locus of the resulting integral curve.
The map from its Jacobian to $A$ is surjective.
Indeed its image abelian subvariety descends to $\kappa$ by rigidity
of homomorphisms of constant abelian varieties. The quotient of $A$
by this image is constant on the curve. Pair dominance for the curve,
as all its cutting rows including $p$ vary, makes the quotient
Albanese map constant on $X$. Its target must therefore be zero.
This is precisely the argument of \cite[Lemma~8.4]{I}, using
\cite[Theorem~6.2]{I}. In particular the dual pullback on degree-zero
classes has finite kernel.

The restriction of our class to the completed curve is supported on
its finite boundary. The second assertion of
Lemma~\ref{lem:units} makes this boundary class defined over the
algebraically closed field containing the frozen data, the curve,
and $z_1$, while $z$ remains general over that field. The finite kernel
of pullback, and the finiteness of multiplication by $m$ on $A^\vee$,
force $m_P(z)$ to be algebraic over that field. Thus its image on $L$
has dimension zero. This proves constancy without a separability
assumption on either homomorphism.

Put $c=s-\dim\overline{m_P(P)}$. The family $L$ lies in a reduced
component $S$ of a generic class fibre, so $c\ge\ell'$. When the
class map is constant take $S=P$. Over the algebraic closure of its
class field, a general point of $S$ is general in $P$ over $\kappa$.
Every component of the generic class fibre has this property, so the
argument may be transported to each of them.
The Poincar\'e formula identifies the row sections on $S$ with sections
$s_y$ of one line bundle $\mathcal L$ on the fixed affine $X$.
Their span is finite-dimensional, since the section on an affine
row open is a finite sum of tensors. Let
\[
 \phi:S\dashrightarrow\PP(\Span\{s_y:y\in S\}),\qquad
 y\longmapsto[s_y],
\]
and denote its image closure by $Y_S$.
Separation makes this map generically injective on geometric points.
Its differential is injective as well. A tangent vector killed
projectively gives a multiple of $s_y$ upon differentiation, so its
differentials at all actual incident columns vanish. Star separability
makes their row normals span the whole cotangent space. The vector
is zero. Hence $\phi$ is birational and is an isomorphism on dense
opens, even for an inseparable class morphism.

We bound the rank of the sections from $L$ after restriction to $Q$.
Fix a general $z_1\in L$ and its point $v_1$. For $u\in V$ denote the
corresponding linear form by $\ell_u$. Equation~\eqref{eq:lg-residual}
shows that
\begin{equation}\label{eq:lg-unit}
 \left(\frac{s_z|_Q}{s_{z_1}|_Q}\right)^m
 \left(\frac{\alpha^*\ell_{v_1}}{\alpha^*\ell_v}\right)^a
\end{equation}
is a unit on $Q$. By Lemma~\ref{lem:units}, over the algebraically
closed field of the frozen data and $z_1,v_1$, it is a constant multiple
of a fixed old unit. On a fixed normal projective compactification,
this follows also by recording its integer orders at the finitely
many boundary primes. These orders are fixed at the geometric generic
point of $L$, and a rational function with their fixed divisor is
unique up to scalar.
The unpowered forms $\alpha^*\ell_v$ span rank at most $s$.
Raising elements of a function field to a characteristic power
preserves linear rank over algebraically closed constants. One
implication follows by Frobenius, and the converse by taking roots
of the scalar coefficients of a linear relation. Lemma~\ref{lem:mult}
and \eqref{eq:lg-unit} therefore give rank at most $s$ for the
restricted sections themselves.

The kernel of restriction in their span has dimension at most one.
For this assertion $p$ and $L$ may have different classes.
Take a normal projective compactification $\overline X$ over $\kappa$
on which the rational Albanese map extends, by closing its graph and
normalizing. Extend the fixed column bundle over its smooth locus by
closing a divisor. The complement of this locus has codimension at
least two, and every Poincar\'e twist extends over $\overline X$.
The rational incidence section has fixed orders along the finitely
many product boundary primes. Both $p$ and a general row of $L$
are general over $\kappa$, so they realize these same orders.
Every linear combination of the sections from $L$ has at least these
orders. A kernel section divided by $s_p$ has no poles on $X$, because
it vanishes on the reduced integral $\Delta_p$, and none on the
boundary by the order comparison. It extends by normality to a section
of the algebraically trivial difference twist on $\overline X$.
A nonzero section of an algebraically trivial line bundle on a
projective integral variety has no zero divisor. Indeed a nonzero
effective divisor has positive intersection with a sufficiently high
power of an ample divisor, whereas an algebraically trivial class has
zero intersection. Such a section trivializes the bundle, whose
section space then consists only of constants. The kernel dimension
is at most one, as asserted.

Let \(Y_0=\overline{\phi(L)}\) in the projective section space. We have
proved
\begin{equation}\label{eq:lg-span}
   \dim Y_0=\ell'\ge s-2M,\qquad \dim\langle Y_0\rangle\le s .
\end{equation}
Moreover \(Y_0\) contains a general point of \(Y_S\) over the
algebraic closure of its class field, namely \(\phi(z)\). Indeed
\(z\) is general over \(\kappa\), and its class has dimension \(s-c\)
over that field.

\subsection{A rational class fibre}

We finish the proof of Proposition~\ref{prop:large} by bringing the
retained graph back into the argument. The affine column open has
been fixed throughout, and $m_P$ is defined over $F$ by
\cite[\S8.1]{I}. There are $\gg q^s$ rows of retained degree
$\gg q^{s-1}$ and $O(q^{s-c})$ class values, with $O(q^c)$ rows in
each fibre on the exact-dimension open. A positive proportion, in the
sense of these orders, of the class values therefore carry
$\gg q^c$ such rows. These values can be selected generically over
the original constants in a further pseudofinite elementary extension.
Indeed every fixed proper subvariety of the class image has only
$O(q^{s-c-1})$ values. Requiring avoidance of finitely many such loci
leaves eligible values. Use the ultrafilter of marked choices from
Section~\ref{sec:scheme}, retaining the same lower bound in the factors.

A reduced geometric fibre component carrying $\gg q^c$ selected rows
is invariant under Galois. Otherwise its rational points lie in its
intersection with a distinct conjugate, which has dimension at most
$c-1$. It thus descends over the enlarged pseudofinite field, which
is perfect. Its smooth open has a rational point. The incidence bundle
on its product with $X$ descends as an exterior product by
\cite[Lemma~8.2]{I}. Trivializing only the row factor supplies a rational
section model. Two geometric identifications change it by a fixed
column factor and scalar row factors, by the product-units argument
in that lemma. Their projective models are linearly isomorphic.
Thus the descended \(Y_S\) has \(\gg q^c\) good rational projective
points. It also has a subvariety satisfying \eqref{eq:lg-span}
through a general point over the new algebraically closed constants.
To see this, take a general row \(z'\) of the selected component
over those constants. It is general in \(P\) over \(\kappa\), by
genericity of its class. Transport the data at \(z\) to \(z'\)
by an isomorphism over \(\kappa\), enlarging the algebraically closed
field as needed. The transported component is the selected one,
as \(z'\) lies on a unique reduced component of its fibre. The
projective change of model just described preserves the span bound.

To evaluate sections of the column bundle, choose a finite affine
cover of $X$ over the enlarged field on which the bundle is trivial
on each chart. Use the first chart containing the column. Changing
charts multiplies the evaluation vector by a nonzero scalar.
This keeps every column of $X$ and presents row sections as
projective linear forms in a fixed finite vector space. Every selected row has
$\gg q^{s-1}$ retained zeros and $O(q^{s-1})$ total zeros on the
fixed target of size $O(q^s)$. Apply Lemma~\ref{lem:pivot} with
$e=s$. In every rational vector subspace of rank $R$ the good
projective points number
\[
                        O(q+q^{R-s+1}),
\]
which also gives $O(q+q^{R-c+1})$ since $c\le s$. The bounded multiplicity of projective forms preserves
the lower count. Since $c\ge\ell'\ge s-2M\ge2$, all hypotheses of
Theorem~\ref{thm:tangent} apply in projective dimension $c$ with
point-bound parameter \(c\). Apply the span bound of that theorem
with \(\delta=c-\ell'\) and \(\nu\le s-\ell'\) from \eqref{eq:lg-span}.
We get
\[
 s\le (s-c)+2+12(c-\ell')+7(s-\ell')
     =2+19(s-\ell')-11(s-c)\le2+38M .
\]
This proves Proposition~\ref{prop:large}.

\section{Few normal directions}\label{sec:small}

When the normal image has small dimension, many columns share a
normal. Asking a row to contain a whole fibre of the normal map
then looks promising, since all the equations together use only
one linear condition at the original row. We shall make this count
on successive row subvarieties, including singular ones. A descent
will give a family in which almost all the variation of a divisor
comes from components made of whole fibres.

\begin{proposition}\label{prop:small}
In the model of Proposition~\ref{prop:model} let \(\mu\) be the
dimension of the normal image at a general row.
If \(\mu\le3M+2\), then \(s\le48M\).
\end{proposition}

\subsection{A moving degree on row subvarieties}

We first extend the ordinary star degree to arbitrary subvarieties.
This extension is needed because the common row loci below need not be
smooth or have their expected dimensions.  All constructions in this
subsection take place over an algebraically closed extension of $\kappa$.
We use the product open from Proposition~\ref{prop:model}, on which every
row divisor is geometrically integral and reduced, its good open is
smooth over rows, and its incident normals span the row cotangent space.

For an integral subvariety $C\subset P$ of dimension $f>0$, consider
its incidence with $f$ ordinary columns.  The good star is integral,
smooth over $C$, and has dimension $sf$.  Its projection to $X^f$ is
dominant and generically finite.  Indeed, at any closed point $r\in C$
one can choose $f$ incident good columns isolating $r$ on $C$.
The spanning of the normals says that their local equations generate
the maximal ideal on $P$.  Thus some such equation cuts each
positive-dimensional germ properly.  Irreducibility of the good row
neighbourhood permits simultaneous avoidance of the finitely many
components at every successive step.  The resulting isolated point
makes the projection quasi-finite there, and equality of dimensions
proves the assertion.  Define $w(C)$ to be its function-field degree,
including the inseparable degree, and put $w(\{r\})=1$.
These degrees are unchanged by algebraically closed extension or by
replacing $C$ by a dense open.  The separability in
Proposition~\ref{prop:model} gives $w(P)=D$.

\begin{lemma}\label{lem:small-budget}
For every integral $C\subset P$ and every closed $r\in C$ one has
\begin{equation}\label{eq:small-multiplicity}
 e_r(C)\le w(C).
\end{equation}
For any $\dim C$ fixed columns, the number of distinct isolated common
rows on $C$ is at most $w(C)$.  If these rows are smooth on $C$, their
isolated scheme lengths have sum at most $w(C)$.
If a column cuts $C$ properly, with integral divisor components $C_i$
and generic lengths $m_i$, then
\begin{equation}\label{eq:small-cut}
 \sum_i m_iw(C_i)\le w(C).
\end{equation}
Consequently every component of the common row base of any collection
of columns in $C$ has weight at most $w(C)$.
\end{lemma}
\begin{proof}
Here is the local comparison underlying all the assertions.  At an
isolated solution, complete the local ring of the star and the local
ring of $X^f$.  Write these rings as $T$ and $R$, respectively.
The ring $R$ is regular of dimension $sf$.  Isolation makes
$\mathfrak m_RT$ primary to $\mathfrak m_T$, so completeness and
Nakayama's lemma make $T$ finite over $R$.  Its rank is at most the
generic degree $w(C)$.  More generally the sum of the ranks of any
finite collection of isolated factors is at most $w(C)$.
To check this even when other fibre points are not isolated, take a
common affine neighbourhood of the nominated points.  After base change
to $R$, its coordinate algebra surjects onto their completed finite
factors.  Surjectivity holds modulo $\mathfrak m_R$ by projection onto
the isolated Artin factors, and then holds by Nakayama, since the
cokernel is a finite $R$-module.  Inverting the nonzero elements of $R$
bounds the sum of the ranks by the generic field degree.

For a finite $R$-module of rank $r_0$ and dimension $sf$, the leading
coefficient of its length modulo $\mathfrak m_R^j$ is
$r_0/(sf)!$.  This follows by comparison with a free module of full
rank, whose kernel and cokernel are torsion, using Artin--Rees.
Since $\mathfrak m_R^jT\subset\mathfrak m_T^j$, comparison with the
Hilbert--Samuel polynomial gives $r_0\ge e(T)$.  For the good star
$T$ is a power-series extension of $\widehat{\mathcal O}_{C,r}$,
so $e(T)=e_r(C)$.  This proves \eqref{eq:small-multiplicity}.
The multiplicity facts used here can also be found in
\cite[Tag 0AZU]{Stacks}.

For arbitrary fixed columns use the closed star.  The closed incidence
is flat over rows, since its Cartier equation stays a nonzerodivisor
on every fibre.  This is the fibrewise flatness criterion, or the local
criterion in \cite[Tag 00MF]{Stacks} applied to that equation.
Its Cartesian powers over $C$ remain flat, have integral geometric
fibres, and are integral with the same generic degree as the good star.
At isolated factors their dimension is $sf$, and the rank comparison
just proved gives a positive rank for each factor.  This proves the
bound for distinct points.  At a smooth row on $C$, the $f$ equations
in the smooth product have the expected codimension.  The local ring
is therefore a complete intersection and Cohen--Macaulay.  The parameters
of $R$ form a system of parameters in its finite completed factor.
Successively they are nonzerodivisors, so that factor is free over $R$.
Its rank equals its special length, proving the stronger assertion.

For \eqref{eq:small-cut}, fix the first column $x_1$ in the
statement and suppose $f>1$. Choose $f-1$ general additional columns.
On each $C_i$ their contribution has total length $w(C_i)$.
These points avoid any prescribed proper closed subset of $C_i$,
by the dimension count for stars.  In particular they avoid the
intersections of components and the exceptions to the Cohen--Macaulay
locus of $C$ along $C_i$.  That locus contains the generic point of
$C_i$, whose local ring on $C$ is a one-dimensional domain.
A composition series of the first divisor at that point spreads,
away from the other components, to a filtration with $m_i$ quotients
isomorphic to the structure sheaf of the reduced $C_i$ on a dense
open. Smooth pullback by the additional-column incidence preserves
this filtration. Over a common dense open of $X^{f-1}$ the stars of
the $C_i$ are finite flat of ranks $w(C_i)$, with no point in the
excluded loci. Their projections are generically finite, and these
exclusions have smaller dimension. The thickened stars are finite
there after further shrinking, by generic finiteness.
Each quotient is flat over this base, so the filtration stays exact
at a general closed tuple $(x_2,\ldots,x_f)$. Thus the isolated
points over the fixed tuple $(x_1,\ldots,x_f)$ contribute
$m_iw(C_i)$ in total for each $i$, including inseparable degrees.

Now allow the first column to vary. The full star is
Cohen--Macaulay near these points. The equation for the first
incidence cuts properly on the integral pullback with $x_1$ free,
so it is a nonzerodivisor there. The cut by the fixed $x_1$ on
the additional-column star is likewise Cartier by flat pullback
from $C$. The free completed factors over the completed local ring
of $X^f$ at the tuple bound the sum of the contributions by $w(C)$.
For $f=1$ the one-dimensional local domain gives the same argument
without additional columns.

Finally, Noetherianity reduces a common base to finitely many equations.
Starting with $C$, follow a component containing the nominated base
component.  Skip an equation when it contains the current component,
and otherwise cut properly and apply \eqref{eq:small-cut}.  Stop when
all equations vanish.  Maximality of the nominated base component says
that this terminal component is the nominated one.
\end{proof}

A rank deficit can now be paid for before the intersection becomes
isolated.  Suppose that a list of columns in $I_p$ has normals of
rank $k$, and let $h$ be the largest dimension of a common row component
through $p$.  Then
\begin{equation}\label{eq:small-deficit}
 s-k-h\le M.
\end{equation}
Indeed, begin with $k$ independent equations.  They cut a unique smooth
germ of dimension $s-k$, with multiplicity one and weight at most $D$.
Every remaining equation has zero linear part on that germ.
Process these equations on reduced branches through $p$.  A vanishing
equation leaves a branch unchanged.  A proper equation replaces it by
its divisor components through $p$, multiplying the branch coefficient
by the generic divisor length.  Keep separate copies if a component
arises more than once.  Lemma~\ref{lem:small-budget} keeps the sum of
coefficients times weights at most $D$.

On a proper step, in a branch local domain $(R_0,\mathfrak m)$ the
equation $g$ belongs to $\mathfrak m^2$.  For large integers $j$,
\[
 \operatorname{length}R_0/(g,\mathfrak m^j)
 \ge\operatorname{length}R_0/\mathfrak m^j
       -\operatorname{length}R_0/\mathfrak m^{j-2}.
\]
The image of multiplication by $g$ modulo $\mathfrak m^j$ is a
quotient of $R_0/\mathfrak m^{j-2}$, which proves this inequality.
Its leading term, and additivity of multiplicity over the divisor
components, show that the sum of child multiplicities, with their
coefficients, is at least twice the parent multiplicity.
Every terminal branch has undergone at least $s-k-h$ proper steps.
Equivalently, the sum of coefficient times multiplicity divided by
two to the number of proper preceding steps never decreases.
It follows that the terminal unnormalized sum is at least
$2^{s-k-h}$.  By \eqref{eq:small-multiplicity} it is at most $D$,
proving \eqref{eq:small-deficit}.

\subsection{Divisors made of whole fibres}

Fix a general row \(p\), set \(K=\overline{\kappa(p)}\) and
\(n=s-1\), and use the normal map \(\alpha:Q\to\PP(T_p^*P)\).
Normalize its image in the relative algebraic closure of the image
field in $K(Q)$.  After shrinking, the resulting factorization has a
flat surjective map
\[
 \pi:Q\longrightarrow U,
\]
where $U$ is smooth of dimension $\mu$, its map to the normal image is
quasi-finite, and the geometric fibres of $\pi$ have irreducible
supports of dimension $n-\mu$.  Relative algebraic closedness gives
geometric irreducibility of the generic fibre \cite[Tag 054Q]{Stacks}.
Its spreading is
\cite[Tag 0559]{Stacks}.  No geometric reducedness of these fibres
is assumed.

For $z\ne p$, call a component of $\Delta_z|_Q$ vertical when it does
not dominate $U$.  Equidimensionality makes its image a divisor.
The inverse image of that divisor has irreducible support, since
$\pi$ is flat with geometrically irreducible fibres.  Thus the vertical
component is its entire reduced inverse image.  In particular it
contains whole fibres.  The locus of whole fibres is closed, since it
is the complement of $\pi(Q\setminus\Delta_z)$ and flat morphisms
of finite presentation are open \cite[Tag 01UA]{Stacks}.
Outside the images of vertical components this locus has codimension
at least two.  A codimension-one component would otherwise yield
another vertical divisor.

For \(z\ne p\) write \(\mathcal V_z\) for the joint code of all
vertical components. We may order the components after a finite
extension. Our next lemma explains why we pass to a normalization.
At a special row, new vertical components may appear. We need to
distinguish them from the components we can obtain as limits of
the old ones.

\begin{lemma}\label{lem:vertical-extension}
Work over an algebraically closed \(K'\supseteq K\).
Let \(C\subset P\setminus\{p\}\) be an integral locally closed
row variety over \(K'\) and \(\nu:N\to C\) its normalization.
Suppose that \(\trdeg_{K'}\mathcal V_z\le a\) at a general row
of \(C\). There is a closed set \(E\subseteq N\times Q\)
with the following properties.
\begin{enumerate}
\item At a general \(b\in N\), the fibre \(E_b\) contains every
vertical component for \(\nu(b)\).
\item At every geometric \(b\in N\), we have
\(E_b\subseteq\Delta_{\nu(b)}|_Q\), and the joint code of the
divisorial components of \(E_b\) has transcendence degree at most
\(a\) over \(K'\).
\end{enumerate}
\end{lemma}

\begin{proof}
We use Chow forms and include the specialization argument.
Choose a projective closure \(\overline Q\subseteq\PP^m\). Let \(\mathcal H\)
parametrize ordered \(n\)-tuples of hyperplanes in \(\PP^m\).
For an integral projective \(J\subseteq\overline Q\) of dimension
\(n-1\), the tuples with common intersection meeting \(J\) form
an irreducible hypersurface \(\mathcal H_J\) of \(\mathcal H\).
Indeed the incidence with a point of \(J\) is a product of projective
bundles over \(J\), of total dimension \(\dim\mathcal H-1\).
It projects properly and has a finite nonempty fibre. Cut \(J\)
to finitely many points by \(n-1\) general hyperplanes and put
the last one through a surviving point. A smaller-dimensional \(J\)
gives codimension at least two. The hypersurface recovers \(J\),
since \(n\) general hyperplanes through a point outside \(J\)
miss \(J\) in their common intersection, by the same dimension count.

Over the geometric generic point of \(N\), take the product of the
irreducible multihomogeneous equations of \(\mathcal H_J\) for
the closures \(J\) of the vertical components. This is the
Chow form of their reduced cycle \cite[pp.~23--24]{Samuel}.
Use \(1\) for an empty list. Its projective coefficient vector
costs at most \(a\) parameters over \(K'\). The vector is invariant
under automorphisms over \(K'(N)\), since the list is intrinsic
up to permutation. The coordinate ratios are therefore purely
inseparable over \(K'(N)\). Raising the polynomial to a characteristic
power if needed gives a polynomial \(R\) up to scalar with a rational
coefficient map on \(N\), still of image dimension at most \(a\).

Close the graph of this map in \(N\) times the projective space
of polynomials of the given multidegree, and take its reduction.
In \(N\times\overline Q\) close the full incidence on \(N\times Q\)
and add \(N\times(\overline Q\setminus Q)\). The fibre of this
closed set at \(b\) consists of the row restriction and the boundary.
It has dimension at most \(n-1\), since the row \(p\) was removed.
The condition that a tuple meet this fibre is closed in
\(N\times\mathcal H\), by properness of \(\overline Q\).

At any point of the graph closure over \(b\), every tuple
annihilating the indicated polynomial must satisfy that meeting
condition. Indeed this holds generically on the graph. The universal
zero set on its product with \(\mathcal H\) is the closure of its
generic fibre. It is cut out by a section of a line bundle, nonzero
on every fibre since the coefficient vector is projective. Its
components have codimension one, whereas a component over a proper
subset of the graph would have codimension at least two.

Thus in each geometric fibre the only possible irreducible factors
come from finitely many divisorial components of the given union.
The multidegree bounds their multiplicities. This gives just finitely
many projective polynomials, also in the constant case. The graph
closure is proper and quasi-finite over \(N\), hence finite. Being
birational over a normal variety it is isomorphic to \(N\)
\cite[Tags 02LS and 0AB1]{Stacks}. We now have a polynomial up to
scalar at every point of \(N\). Its coefficient vector lies in the
closure of the original image, so it costs at most \(a\) parameters.

Include \(x\in Q\) in \(E_{b}\) if this polynomial vanishes on
all tuples of hyperplanes through \(x\). This is a closed condition,
as is seen by expanding in local coordinates on the bundles of
hyperplanes through the point. The space of such tuples is irreducible,
so one factor must already vanish identically on it. The recovery
property of \(\mathcal H_J\) shows that \(E_{b}\) is the union
in \(Q\) of the corresponding divisors. Their codes are algebraic
over the coefficients with \(K'\), as required.
\end{proof}

\subsection{A descent by whole fibres}

We prove Proposition~\ref{prop:small} by contradiction. Suppose
\(s>48M\). We may use \(M\ge9\). Indeed \(M\ge3\) gives
\(s\ge145\), so \(D\ge2s-2\) gives \(M\ge8\). Repeating with
\(s\ge385\) gives \(M\ge9\).

We will find a large row family of weight at most \(D\) on which the
vertical components vary in at least \(36M\) parameters. We first
find a single row with at least \(37M\) parameters of variation. The distinction
matters because this row might be special in the ambient row variety.

Choose \(k=38M\) jointly general \(u_i\in U\) over \(K\).
Impose all columns of the \(k\) fibres \(\pi^{-1}(u_i)\).
Finitely many equations suffice by Noetherianity, and their normals
have rank at most \(k\). Let \(B\) be a largest component through
\(p\) of their common row locus. By \eqref{eq:small-deficit},
\[
                   h:=\dim B\ge s-k-M>0 .
\]
Take \(z_*\) general on \(B\) over the algebraic closure of
\(K(u_1,\ldots,u_k)\). It differs from \(p\) and is general over
\(\kappa\), since \(B\) contains \(p\).

Put \(d_*=\trdeg_K z_*\). Each \(u_i\) lies in the proper locus
of whole fibres for \(z_*\). If exactly \(j\) of them belong to its
divisorial components, counting parameters in both orders gives
\[
 k\mu+h\le d_*+k(\mu-2)+j\le d_*+k(\mu-1).
\]
Thus \(d_*\ge s-M\) and \(j\ge k-M\). Given \(\mathcal V_{z_*}\)
each of the \(j\) selected points lies on a specified divisor of \(U\).
They are jointly general over \(K\), so
\begin{equation}\label{eq:small-start}
         \trdeg_K\mathcal V_{z_*}\ge j\ge37M .
\end{equation}

\medskip
\noindent\emph{The descent step.}
Start with \(K_0=K\) and \(C_0=P\setminus\{p\}\). At step \(i\)
we have an integral row family \(C_i\) over an algebraically closed
\(K_i\) with \(z_*\in C_i\) and \(w(C_i)\le D\). We maintain
\begin{equation}\label{eq:small-gap}
 d_i:=\trdeg_{K_i}z_*=d_*-i,\qquad
 0\le\dim C_i-d_i\le s-d_*-i .
\end{equation}
In particular \(i\le M\). The chain rule gives
\[
  \trdeg_{K_i}\mathcal V_{z_*}\ge 37M-i\ge36M .
\]
Here \(\mathcal V_{z_*}\) is algebraic over \(K(z_*)\), so its
loss of transcendence degree is at most the loss of \(z_*\).
The fields \(K_i\) themselves may have gained far more parameters.

Stop if the vertical list at a \emph{general} row of \(C_i\)
has transcendence degree at least \(36M\) over \(K_i\).
Otherwise apply Lemma~\ref{lem:vertical-extension} with \(a=36M-1\)
and choose a lift \(b\) of \(z_*\) to the normalization \(N\) of
\(C_i\). There is a vertical component \(J\) at \(z_*\) which is
neither defined over \(K_i\) nor contained in \(E_b\). Otherwise
the entire list is algebraic over \(K_i\) and the codes of the
divisorial components of \(E_b\), a contradiction.

Choose \(u\) general on the base divisor of \(J\) over
\(\overline{K_i(z_*)}\), which includes \(b\). This \(u\) is
general on \(U\) over \(K_i\). Indeed a proper \(K_i\)-subvariety
containing it would have that divisor as a component, defining
also \(J\) over \(K_i\). Its fibre lies on the row \(z_*\) and
is not contained in \(E_b\), by the choice of \(J\) and openness
of \(\pi\). With \(K_{i+1}=\overline{K_i(u)}\) we have
\[
        \trdeg_{K_{i+1}}z_*=d_i+(\mu-1)-\mu=d_i-1.
\]
We claim that the same fibre costs the ambient family at least
\emph{two} dimensions.

Consider all \((b',u')\in N\times U\) satisfying
\[
 \pi^{-1}(u')\subseteq\Delta_{\nu(b')},\qquad
 \pi^{-1}(u')\not\subseteq E_{b'} .
\]
The first condition is closed and the second open, by openness
of the base change of \(\pi\). At general \(b'\) the permitted
\(u'\) have dimension at most \(\mu-2\), since \(E_{b'}\) contains
all vertical components. At every other \(b'\) the dimension is
at most \(\mu-1\) by separation. Hence the total dimension is at
most \(\dim C_i+\mu-2\), also when \(\mu=1\) and the generic
fibre is empty. Since \(u\) is general over \(K_i\), the fibre
of this relation over \(u\) has dimension at most \(\dim C_i-2\).
It contains \(b\).

Take a component through \(b\) of the closed condition alone on
\(N\) for this \(u\), and let \(C_{i+1}\) be its image in \(C_i\).
This component meets the open condition, and normalization is finite.
Thus \(C_{i+1}\) is integral over \(K_{i+1}\), contains \(z_*\)
and has dimension at most \(\dim C_i-2\). This proves
\eqref{eq:small-gap} at the next step.

For the weight estimate the image need not be a component of the
whole common base downstairs. Cut on \(N\) with the pullbacks of
the column equations of \(\pi^{-1}(u)\). Follow a chain of components
to the chosen one as in Lemma~\ref{lem:small-budget}. At each proper
step the new component maps finitely onto a subvariety of codimension
one in the previous image. It is therefore a component of the
proper cut by that column on the previous image. Applying
\eqref{eq:small-cut} downstairs at each step gives
\(w(C_{i+1})\le w(C_i)\), as required.

The nonnegative integer \(\dim C_i-d_i\) drops strictly at each
step. We must stop with an integral family \(C=C_i\) such that
\begin{equation}\label{eq:small-stop}
 \dim C\ge s-2M,\qquad w(C)\le D,\qquad
 \trdeg_{K_i}\mathcal V_z\ge36M
\end{equation}
for a fresh general row \(z\) of \(C\) over \(K_i\).
As \(C\) contains \(z_*\), this \(z\) is general over \(\kappa\).

\subsection{How many horizontal components can vary?}

Call the remaining components of \(\Delta_z|_Q\) horizontal, and let
\(\mathcal R\) be their joint code. We retain their multiplicities
and order them on a finite labelling cover. We will show that
\(\trdeg_{K_i}\mathcal R\le M/8\). In fact, if many horizontal
components can vary, we can prescribe the positions at which a
column lies on one of them. The number of choices will exceed
the degree available on \(C\).

Suppose otherwise. Put \(j=36M\) and \(r_0=\lfloor M/8\rfloor+1\).
For each word of length \(j\) with \(r_0\) horizontal letters and
\(j-r_0\) vertical letters, first choose \(r_0\) algebraically
independent entries of \(\mathcal R\) over \(K_i\).
Assign them to the horizontal positions. Then at each vertical
position choose an entry of \(\mathcal V_z\) transcendental over
\(K_i\) and all previously chosen entries. This is possible by
\eqref{eq:small-stop}, since fewer than \(j\) entries have been
chosen. At each position use a component supplying its entry.
Repetitions are allowed. Every sublist of \(a\) positions has
joint component code of transcendence degree at least \(a\).
We need no independence of the two full lists.

Write \(h'=\dim C\), so \(h'>j\). Lemma~\ref{lem:overlap}
gives a dominant generically finite projection to \(Q^j\times
X^{h'-j}\) for each word, by adding \(h'-j\) ordinary columns.
We may require that the row is isolated on \(C\) by these equations
and that each of the first \(j\) columns avoids all other components
of its row restriction. We may also require that the vertical
and horizontal labels are correct, by constructibility of the
fibre dimensions. These conditions hold at the general point of
each labelled incidence family. Their images contain dense opens
of the target. Choose one tuple in the intersection of those opens.
Different words must give different rows, since their components at
a position of disagreement cannot coincide.

The number of words is
\[
  \binom{j}{r_0}\ge (j/r_0)^{r_0}
    \ge \left(\frac{288M}{M+1}\right)^{(M+1)/8}>2^{M+1}.
\]
Indeed \((j/x)^x\) increases from \(x=(M+1)/8\) to \(r_0\)
as \(j/r_0>3\), and \(288M/(M+1)>256\) for \(M\ge9\).
This contradicts the bound of \(w(C)\le D<2^{M+1}\) on isolated
rows from Lemma~\ref{lem:small-budget}.

Take the locus \(L\) of \(z\) over
\begin{equation}\label{eq:small-freezing-field}
                   K_L=\overline{K_i(\mathcal R)} .
\end{equation}
We include algebraic labels but do not adjoin \(z\).
The conclusion is
\begin{equation}\label{eq:small-L}
       \ell:=\dim L\ge s-17M/8,\qquad w(L)\le D .
\end{equation}
For the weight, \(L\) is a component of the common base in \(C\)
of all columns on the fixed horizontal supports. It lies in that
base. If a larger component contained \(L\), its general row over
\(K_L\) would still have each fixed support as a divisor component
on \(Q\), by dimension and separation. The fixed codes would then
be algebraic over that row and \(K_i\). Its transcendence degree
over \(K_i\) would exceed \(\trdeg_{K_i}\mathcal R+\ell=h'\),
impossible on \(C\). Lemma~\ref{lem:small-budget} proves the bound.
Spreading the labelled components and taking the smooth locus of
\(L\) gives a dense row open on which, outside the fixed horizontal
supports, the incidence on \(Q\) is a union of whole \(\pi\)-fibres.

\subsection{Two class maps of small image}

We may now use $L$ from \eqref{eq:small-L}.
Write $J=\Alb_{\mathrm{rat}}(P)$, let $a_P:P\to J$ be its pointed
map, and let $m_X:X\to J^\vee$ be the mixed class map of the
incidence.  These pointed data are defined over $F$, by the descent
in \cite[\S8.1]{I}.  For an abelian subvariety $J_0\subset J$ put
\[
 f_{J_0}:P\longrightarrow J/J_0,
 \qquad
 g_{J_0}:X\xrightarrow{m_X}J^\vee\longrightarrow J_0^\vee.
\]
Let $J_0$ be generated by the differences of $a_P(L)$.
It descends to $\kappa$, although $L$ need not do so.
For example, prime-to-characteristic torsion is dense in an abelian
subvariety, and all torsion points of the constant abelian variety $J$
over an algebraically closed extension already belong to $J(\kappa)$.
The closure of those torsion points defines $J_0$ over $\kappa$.
The map $f_{J_0}$ is constant on $L$, so its image has dimension at
most $s-\ell\le17M/8$.  Here the general point $z$ of $L$ is a general
row over $\kappa$, which permits the fibre-dimension comparison.

We next show that $g_{J_0}$ is constant on the reduced geometric generic
fibre of $\pi$.  Let $A$ be the algebraic closure of the data of $L$
and the generic base value in $U$. Choose $x'$ general on the
reduced fibre over $A$, put $A'=\overline{A(x')}$, and choose $x$
general on the same fibre over $A'$. Both points miss the fixed
horizontal divisors. On the smooth row open of $L$ constructed
above their column divisors have the same support, since outside
the fixed supports incidence is constant along whole fibres.
These divisors are proper. Indeed, take a row other than $p$ over the algebraic closure of
the data of $L$ in this open. Separation of rows gives a column divisor
distinct from $\Delta_p$, so it cannot contain $Q$. Both columns
are general in $Q$ over the data of $L$ alone.
The support for $x'$ is defined over $A'$, hence so are all primes
of the divisor for $x$. Its multiplicities are integers, so its
line-bundle class on this row open is also defined over $A'$.

By the Poincar\'e formula of \cite[\S8.1]{I}, the difference class is
the pullback of $g_{J_0}(x)-g_{J_0}(x')$ along the translated map
$L\to J_0$.  To see why this detects algebraicity despite the open
row domain, choose finitely many curves in that domain whose completed
Jacobians together map onto $J_0$.  Such curves exist because the
image differences generate $J_0$.  Points of a smooth connected
variety can be joined by chains of curves.  If the curves already
chosen generate a proper abelian subvariety, choose another chain
whose image is nonconstant in its quotient.  Its addition strictly
increases the generated abelian subvariety, so finitely many suffice.
Choose the curves over $A'$, before
$x$, and normalize their projective completions.  Their maps to $J_0$
extend to those completions.  On each completed curve the difference
bundle equals a bundle over $A'$ up to a divisor supported
on the finite boundary.  Every integral boundary divisor is also
defined over that field.  Dualizing the surjection from the product
of these Jacobians to $J_0$ gives a map from $J_0^\vee$ with finite
kernel.  Thus $g_{J_0}(x)$ is algebraic over $A'$.
Since $x$ was independently general in an irreducible reduced fibre,
$g_{J_0}$ is constant on that fibre.

The alternative and the construction of $L$ are invariant under
$\kappa$-isomorphisms of the general row.  Thus we may realize that
row by a general $p$ represented by rational rows in a further
marked ultraproduct. The distinguished Frobenius fixes $p$.  Use a cotangent frame
over $F(p)$ when discussing its intrinsic normal map.  The preceding
constancy means constancy on each reduced geometric generic component
of that intrinsic map, independently of the chosen $K$-open $Q$.
Let $J_1,\ldots,J_r$ be all conjugates of $J_0$ over $F$, and put
$J_*=J_1+\cdots+J_r$.  This is a finite sum and descends to $F$.
The elementary extension meets $\overline F$ in $F$, so the Frobenius
still generates the action on these constant data.  Because it fixes
$p$, each conjugate map has the same constancy property on the same
geometric components of the intrinsic normal fibre.
The map $J_*^\vee\to\prod_iJ_i^\vee$ has finite kernel, by dualizing
the sum.  Therefore $g_{J_*}$ has image dimension at most $\mu$ on
$Q$.  A general column on $Q$ is a general column of $X$ over
$\kappa$ when $p$ varies.  Its fibre on $Q$ has dimension at least
$n-\mu$, so its fibre on $X$ has at least that dimension.
Also $f_{J_*}$ is still constant on the original $L$.
Writing $f=f_{J_*}$ and $g=g_{J_*}$, we have proved
\begin{equation}\label{eq:small-images}
 a:=\dim\overline{f(P)}\le s-\ell\le17M/8,
 \qquad b:=\dim\overline{g(X)}\le\mu+1\le3M+3.
\end{equation}

\subsection{A rational product with the same geometry}

Set $d=s-a$ and $e=s-b$, so that $d\ge\ell$ and
$e\ge s-3M-3$.  Both are at least two.
At a general edge $(r,x)$, the reduced component $Z$ of the $g$-fibre
through $x$ cannot be wholly incident to $r$.
Indeed fix $x$ and this component over $\overline{\kappa(x)}$.
The row $r$ is general in $\Delta^x$ over that field.  Containment
would force $\Delta^x\subseteq\Delta^{x'}$ for every $x'$ in $Z$
over that field, contrary to separation when $x'\ne x$.
The same argument on the other side proves noncontainment of the
component $S$ of the $f$-fibre through $r$.
Consequently the incidence in their product is proper on both sides.
Its dimension is at most $d+e-1$.  Since the full incidence has
dimension $2s-1$, its image in
$\overline{f(P)}\times\overline{g(X)}$ has dimension at least $a+b$.
It is therefore dominant.

We select the counting cell with these same geometric properties.
Spread the generic components, their smooth marked opens and the
noncontainment conditions.  On a fixed dense edge open each row has
$O(q^{e-1})$ neighbours in its column component, and each column has
$O(q^{d-1})$ neighbours in its row component.  The marked point lies
on just one reduced fibre component and is smooth there.
These conditions are constructible after a finite extension for
labelling, and simultaneous conjugation makes their exceptional
locus defined over $F$.  Removing that locus loses only
$O(q^{2s-2})$ edges.  Pairs of base values number $O(q^{a+b})$,
and each supports $O(q^{d+e-1})$ remaining edges.  Values in a fixed
proper closed subset of the base product contribute only
$O(q^{2s-2})$ edges, by dominance and the same fibre bound.
The positive-density retained edges therefore supply a generic pair
of values supporting $\gg q^{d+e-1}$ edges.  More precisely, exclude
any fixed finite list of proper closed subsets before choosing a
high-count pair, and pass to a further pseudofinite elementary
extension $F'$ by the marked choices of Section~\ref{sec:scheme}.
Write $k'=\overline{F'}$.

If $a=0$, the row fibre is $P$, and if $b=0$, the column fibre is $X$.
In general, one pair of geometric components $S,Z$ carries that edge lower bound.
They descend to the enlarged pseudofinite field.  A rational marked
point on a unique reduced geometric component fixes that component
under Frobenius, and hence defines it over the field.  Restrict to
smooth pointed opens.  The partial caps show that there remain
$\gg q^d$ rows, each with $\gg q^{e-1}$ retained neighbours, and
$O(q^e)$ columns in total.  They also justify later dense-open
restrictions of either component, since a proper row subset costs
$O(q^{d+e-2})$ edges and a proper column subset costs the same order.

On this very product $S\times Z$, the incidence line bundle is an
exterior product.  The row Albanese image lies in a translate of
$J_*$, and the column mixed parameter restricted to $J_*$ is constant.
The Poincar\'e formula therefore kills the mixed factor on the product.
Apply \cite[Lemma~8.2]{I} to the pointed smooth opens to descend the
exterior product to the enlarged field.  After trivializing on affine
opens, write the actual equation as a sum of tensors of minimal length.
Its row and column vectors each span their ambient spaces, by minimality.
It defines a rational projective row map
$\phi:S\dashrightarrow Y$, with $Y$ the image closure.
Remove the loci of zero row vectors and zero column vectors, namely
the rows containing all of $Z$ and the columns containing all of $S$.
Noncontainment makes both loci proper, and the partial caps justify
these restrictions.  A row vector is then nonzero and has at most
$O(q^{e-1})$ total column zeros, while the retained lower bound is
$\gg q^{e-1}$.
Lemma~\ref{lem:pivot} applies with this value of $e$, even when $e<s$.
It gives, counting row occurrences, at most
\begin{equation}\label{eq:small-concentration}
 O(q+q^{R-e+1})
\end{equation}
in every rational vector subspace of rank $R$.
Equal projective images have bounded multiplicity by that lemma.
The $\gg q^d$ rows therefore give $\gg q^d$ distinct images,
so $\dim Y=d$ and $\phi$ is generically finite.
In \eqref{eq:small-concentration} one may replace $e$ by
$c=\min(d,e)$, which weakens the bound and ensures $2\le c\le d$.

\subsection{Degree near a general image point}

Theorem~\ref{thm:tangent} needs a subvariety of controlled degree
through a general point of \(Y\). We now recover one from \(L\).

Take a general row $z$ of the selected $S$ over $k'$, which contains
all the data of the counting cell.
It is general over $\kappa$, because $a+d=s$.
Transport the original auxiliary construction to $z$ over $\kappa$,
keeping $J_*$ fixed, and make its frozen field independent of the
additional cell data over $\overline{\kappa(z)}$.
Write $t=f(z)$ and $u$ for the selected column base value.
The transported field $K_L$ of \eqref{eq:small-freezing-field}
contains $t$, and
\[
 \trdeg_{K_L}z=\ell,
 \qquad
 \trdeg_{K_L(z)}u=\trdeg_{K_L}u=b.
\]
The second equality follows from genericity of the cell pair and
independence in the transport.  Thus
$\trdeg_{K_L(u)}z=\ell$.
The component $S$ through $z$ is algebraic over $t$, and $Z$ is
algebraic over $u$.  A geometric exterior-product presentation may be
chosen over the algebraic closure of these two values.
Hence $z$ remains general on the transported $L$ for that presentation,
and $L\subset S$ by uniqueness of the component at $z$.
Changing between two minimal presentations only changes the row image
by a projective isomorphism.  Indeed the ratio of two product
trivializations is a unit on a product, which factors into a row unit
and a column unit by the unit factorization used in the proof of
\cite[Lemma~8.2]{I}.  Minimal tensor presentations then differ by
invertible changes of basis.  This identifies the geometric image
with the counting image already selected.

Put $Y_L=\overline{\phi(L)}$.  It has dimension $\ell$, since $\phi$
is quasi-finite near the general row.  We claim
\begin{equation}\label{eq:small-degree-image}
 \deg Y_L\le w(L)\le D.
\end{equation}
Use the projective closure when taking this degree.
The hyperplanes furnished by columns of $Z$ have empty common base,
since the column vectors span the dual ambient space.
Choose $\ell$ independently general such columns.
At each step their hyperplane avoids every associated point of
the previous section, and the Hilbert-polynomial differences give
final total length $\deg Y_L$.
A prescribed subset of dimension less than $\ell$ is avoided by the
final intersection.  Indeed each of its points imposes a proper
condition on every independently varying column, so the incidence
with $\ell$ columns has dimension below that of the parameter space.
Apply this to the complement of a finite flat open of
$\phi|_L$, obtained by first restricting to the smooth affine
trivialization domain and then taking the full preimage of a dense
open of $Y_L$ on which this restriction is finite flat.  Such an open
exists by generic finiteness and generic flatness.  If its rank is $r_0$, the pulled-back isolated
lengths sum to $r_0\deg Y_L$.  These are the actual $\ell$ column
equations on smooth rows of $L$, up to units.  The length assertion
of Lemma~\ref{lem:small-budget} bounds their sum by $w(L)$.
This proves \eqref{eq:small-degree-image}, including in the purely
inseparable case.

The point \(y=\phi(z)\) of \(Y_L\) is general on \(Y\) over \(k'\). By
\eqref{eq:small-concentration} we can apply Theorem~\ref{thm:tangent}
to \(Y\) with \(c=\min(d,e)\ge s-3M-3\).
Use its degree bound with \(Y_0=Y_L\), \(\delta=d-\ell\le17M/8\)
and \(m_0\le M\) by \eqref{eq:small-degree-image}. This gives
\[
       s-3M-3\le c\le 2+12\cdot17M/8+19M=2+89M/2 .
\]
Thus \(s\le5+95M/2<48M+1\) since \(M\ge9\).
As \(s\) is an integer this contradicts \(s>48M\), completing
the proof of Proposition~\ref{prop:small}.

\section{Returning to the chosen columns}\label{sec:transfer}

We have proved that a general $s$-tuple of columns has at least
$t+2$ common rows over the algebraic closure. Two steps remain.
We need many tuples whose rows and labels are simultaneously rational,
and we need these tuples inside our arbitrary choice of columns.

Write $L_X,L_P$ for the column and row label spaces in
Proposition~\ref{prop:model}, using the same symbols for their rational
points in the finite factors. On $L_X^s$ consider the relation
$\mathcal R$ of ordered tuples with distinct underlying columns and
distinct original column projections, admitting $t$ common row labels
in $\Gamma$ with distinct underlying rows and distinct original row
projections. All $st$ labelled edges must be present. This is a fixed
formula. It imposes neither membership in the chosen sets nor survival
after the edge deletions.

\begin{lemma}[Realizing a common mark]\label{lem:certificate}
In the geometry of Proposition~\ref{prop:model}, suppose we have the
following data over $F$, on dense opens.
\begin{enumerate}
\item A geometrically integral finite \'etale cover $T\to X$ with
column labels recovered along a finite radicial surjection from a
column-label stratum onto $T$.
\item A geometrically integral variety $Y_0$ with a dominant generically
finite map to $T\times_X I$ and a compatible map to the row labels $L_P$.
Its rational points certify legitimate edges, with the recovered
column label in a prescribed set $S$.
\item The geometric action on the $D$ common rows of $s$ columns
contains $A_D$, with $D\ge 2s-2$.
\end{enumerate}
Then $\gg q^{s^2}$ ordered tuples of $s$ labels in $S$ with distinct
underlying and original columns admit at least $D-2$ distinct common
rows. Each such row has a single rational label certifying all $s$ edges.
\end{lemma}

\begin{proof}
We give the application of \cite[Sections~25--28]{I} with the parts
exchanged. It uses the geometry of the two star maps and the degree
caps on the full incidence. It needs no bound on the number of common
neighbours in the retained graph.

By \cite[Lemma~25.1]{I}, passing to $T^s$ preserves the alternating
action. To insist on one label per common row, take the separable
parts of the certificate and label maps. They remain compatible since
a separable row-label element stays separable after adjoining the
incidence field. The remaining finite radicial surjections are universal
homeomorphisms, bijective on points over perfect fields.

Take the relative algebraic closure of the row field $F(P)$ in the
separable certificate field. On the resulting finite cover of $P$
the general certificate fibre is geometrically integral, and it
dominates the corresponding incidence fibre by generic finiteness
and equality of dimensions. As in \cite[Section~26]{I}, the product of
$s$ such fibres over the same lifted row gives the mark. Its total
space has dimension $s+s(s-1)=s^2$ and gives a geometrically connected
finite \'etale cover on an open of $T^s$. Each mark remembers one
row label and all $s$ edge certificates. Bounded original projection
fibres let us impose distinct original columns on this open.

Here $D\ge12$, so the alternating case of
\cite[Theorem~21.1 and Proposition~26.2]{I} applies.
The arithmetic Frobenius coset has an element acting on the underlying
rows by the identity or a transposition. By simultaneous correction
we can fix a mark in each of at least $D-2$ row positions
\cite[Proposition~27.1 and Corollary~27.2]{I}.
Arithmetic realization \cite[Lemma~28.1]{I} yields $\gg q^{s^2}$
rational input tuples with those marks simultaneously. Unique label
recovery gives the conclusion as in \cite[Theorem~28.2]{I}.
In particular $D-2\ge1$, so each input label passes the test for $S$.
\end{proof}

\begin{lemma}\label{lem:full-cell}
Let $S\subseteq L_X$ be defined by a fixed formula, with parameters
allowed to vary. If $S$ supports $\gg q^N$ edges of the full labelled
relation, then
\[
                      |\mathcal R\cap S^s|\gg q^{s^2}.
\]
The implied constant may depend on the formula and the density.
\end{lemma}

\begin{proof}
Following the cell argument in \cite[Proposition~4.1]{II}, we change
the certificates and keep the incidence geometry. Choose a geometrically
integral $s$-dimensional stratum of the column labels carrying
$\gg q^N$ edges of the restricted relation. Such a stratum exists by
equivariant stratification and the full degree bound $O(q^{s-1})$.
Its separable part gives the cover $T\to X$ of
Lemma~\ref{lem:certificate}. The stratum itself need not lie in $S$.

The product $T\times_X I$ is geometrically integral by smoothness and
geometric integrality of the fibres over $T$. Work on dense affine
opens, losing only $O(q^{N-1})$ edges by the degree caps and bounded
label multiplicities. Apply \cite[Lemma~3.1 and Section~5]{I} with
membership in $S$ included in the formula and the row label as a
coordinate. A top-dimensional piece $Y_0^S$ is geometrically integral
and maps dominantly and generically finitely to $T\times_X I$, since
both have dimension $N$ and the forgotten labels have finite fibres.
Its row-label image has geometrically integral closure of dimension
$s$ by dominance over $P$ and finiteness of the label map.
This supplies the second hypothesis. Proposition~\ref{prop:model}
gives the third. By Theorem~\ref{thm:degree} we may retain
$t\le D-2$ of the marked rows. Their original projections are distinct
at a shared column label, as required.
\end{proof}

\subsection{An arbitrary subset of a definable cell}

\begin{proof}[Proof of Theorem~\ref{thm:packing}]
Apply Tao's algebraic regularity lemma~\cite{Tao} in the form of Pillay and
Starchenko~\cite[Corollary~1.3]{Pillay}, which applies in every
characteristic. The nonempty label spaces and their finite powers
can be presented as definable subsets of affine spaces, using disjoint
charts. For each coordinate of $\mathcal R$ use the bipartition
into that coordinate and the remaining $s-1$ coordinates. It gives
partitions of $L_X$ and $L_X^{s-1}$ into boundedly many definable
cells of bounded complexity. On each cell pair $U,V$ there is a
density $d_{UV}$ such that for arbitrary $U'\subseteq U$, $V'\subseteq V$,
\begin{equation}\label{eq:transfer-cut}
 \left|\sum_{U'\times V'}(1_{\mathcal R}-d_{UV})\right|
                \ll q^{-1/4}|U|\,|V|.
\end{equation}
The notation places the chosen coordinate first.

Refine the $s$ partitions on the single-coordinate side together.
Some cell $S$ carries $\gg q^N$ labelled lifts of surviving edges.
It has bounded definable complexity, with parameters that may vary
along the sequence. Among the finitely many formats choose one
formula on a member of the ultrafilter. Let $C$ be the labels in $S$ projecting to the
chosen columns $C'$. The full degree bound and $|L_X|=O(q^s)$ give
$|C|\gg q^s$ and $\theta=|C|/|S|\gg1$. The function
$f=1_C-\theta 1_S$ has sum zero on each cell $U$ of each original
partition. Thus
\[
 \left|\sum_{\mathbf z\in L_X^s} 1_{\mathcal R}(\mathbf z)
                f(z_i)\prod_{j\ne i}g_j(z_j)\right|
              \ll q^{s^2-1/4}
\]
for all $0\le g_j\le1$. Indeed, on each cell pair the contribution
from $d_{UV}$ vanishes. Apply~\eqref{eq:transfer-cut} separately
to the positive and negative parts of $f$ and to the product on
the remaining coordinates, writing bounded nonnegative functions
as integrals of their level-set indicators. Now sum, using
$\sum_{U,V}|U|\,|V|=|L_X|^s=O(q^{s^2})$.

Replace the $s$ factors $1_C$ successively by $\theta 1_S$.
Lemma~\ref{lem:full-cell} yields
\[
                |\mathcal R\cap C^s|
                  =\theta^s|\mathcal R\cap S^s|+O(q^{s^2-1/4})
                  \gg q^{s^2}.
\]
For each of these tuples fix one witnessing list of $t$ row labels.

Each witnessed edge projects to $G_0\subseteq G$ with its column
in $C'$. Hence only missing rows and deleted edges on $A,C'$ can
spoil the witness. The missing $o(q^s)$ original rows account for $o(q^N)$ labelled
edges by bounded projection multiplicity and the degree bound.
On $A,C'$ we deleted only $o(q^N)$ original edges, again with
bounded label multiplicity. A single bad labelled edge can occur
in witnesses for at most $O(q^{(s-1)^2})$ tuples. Once its position
is specified, every other column label is adjacent to its row label
and has $O(q^{s-1})$ choices. Since $N+(s-1)^2=s^2$, some tuple
keeps all its witnessing edges. It projects to a prescribed rectangle
of surviving edges, contrary to~\eqref{eq:side}.
\end{proof}

\section{Constructions over every finite field}\label{sec:examples}

The upper examples use random equations of several weighted degrees. A finite intersection of these equations has a controlled number of geometric points. We first arrange that every prescribed list of columns gives such an intersection. To control both orientations, we instead use one symmetric equation on a set whose short lists have independent evaluations. We give the characteristic modifications explicitly, since the constructions in \cite{Cut} are stated using prime fields.

\subsection{The cut estimate in arbitrary characteristic}

We use the polynomial spaces and parameters of \cite[Section~2]{Cut}. In this subsection all notation is local. Take integers $S\ge2$, $T\ge S^2$ and nonnegative integers
$B,R,P$. We may take $q\ge5$ without any restriction on the prime
underlying $q$. Put
\[
 u=\lceil\sqrt{6T/S}\rceil,\qquad
 v=\lceil(24T)^{1/4}\rceil,\qquad
 w=\begin{cases}u+v& R=0,\\2u+v& R>0,\end{cases}
 \qquad b=B+R+w.
\]
Take coordinates $y,z,e$ of lengths $B,R,w$, respectively, and write $x=(z,e)$. Let $\mathcal H$ be spanned by all monomials of degree at most two, the cubic monomials in $x$, and the quartic monomials in $e$. Let $\mathcal C$ consist of the polynomials
\[
 Q(x)+\sum_{j=1}^B y_j A_j(x),\qquad \deg Q\le2,\quad\deg A_j\le1.
\]
For $1\le i\le w$ define $\delta_i$ as the least integer $j\ge4$ with $\binom{i+j}{i}\ge T$. The numerical estimate in \cite[Section~2.1]{Cut} gives
\begin{equation}\label{eq:exterminal}
 \log_2\prod_{i=1}^w\delta_i\le2w+3v+2\log_2T.
\end{equation}
For completeness, $\delta_i\le4T^{1/i}$ for $i\le3$, and
$\delta_i=4$ for $i\ge v$. For $4\le i\le v$ take
$j=\lceil16T^{1/4}/i\rceil\ge4$. Vandermonde's identity gives
$\binom{i+j}{i}\ge\binom i4\binom j4\ge(ij/16)^4$ and $ij\le9v$.
Hence $\prod_i(\delta_i/4)\le T^2(9v/4)^v/v!\le T^2 8^v$.

Suppose that $0\le P\le R$, $B-P\ge S$, and $2(B+R)^2\le T$. Fix $P$ equations in $\mathcal C$ whose weight-five leading forms, for weights three on $y$, two on $z$ and zero on $e$, have common cone of
dimension $B+R-P$ in $\A^{B+R}$. Add $B+R-P$ independent uniform equations from $\mathcal H$ and then $w$ independent uniform equations of respective degrees at most $\delta_w,\ldots,\delta_1$. The conclusion of \cite[Lemma~6]{Cut}, over every sufficiently large finite field, is that the intersection is finite except with probability at most
\begin{equation}\label{eq:exfailure}
 q^{-2T}+b4^b\Big(\prod_i\delta_i\Big)q^{-T}.
\end{equation}
Whenever finite, it has at most
\begin{equation}\label{eq:exwidth}
 2^b(3/2)^R(5/6)^P\prod_i\delta_i
\end{equation}
distinct geometric points. For independent uniform initial equations, their cone condition fails with probability at most $P2^Pq^{-(B-P+1)}$.

Here is why the proof of that lemma applies in the remaining characteristics. Its quadratic rank estimate is \cite[Lemma~5]{Cut}, which already holds over every algebraically closed field. In detail, take $j$ basis vectors from the cones spanning a
$j$-space, each cone of dimension at least $u$. Vanishing of a quadratic
on the union kills the $j$ diagonal coefficients by evaluation on the
basis. At the $i$th vector the radial line lies in the tangent space
of a component through it. Annihilating this tangent space imposes at least
$u-1$ independent conditions on coefficients of pairs containing $i$,
since the differential of $X_iX_k$ there is $dX_k$ for $k\ne i$.
Use the same ordering of pairs for row reduction at every vector.
A leading pair can occur at most twice, once per endpoint. Taking
one row per distinct leading pair gives at least $j(u-1)/2$ independent
conditions, hence rank at least $j(u+1)/2$ also in characteristic two. In the leading-cone argument take conjugates under the $q$-power Frobenius. Their union and its linear span are defined over $\F_q$. The power substitutions used to compare dimensions are finite and surjective over the algebraic closure in every characteristic. The subsequent restriction-rank and component counts therefore give exactly \eqref{eq:exfailure}.

The final point count requires separable substitutions. If the characteristic does not divide $j$, use $h_j(t)=t^j+c$ with $c$ avoiding the finitely many relevant coordinate values. If the characteristic divides $j$, use $h_j(t)=t^j+t$. This polynomial has derivative one and every fibre over the algebraic closure consists of $j$ distinct points. Apply these substitutions with $j=6,4,3$ in the $y,z,e$ blocks. Their degrees are unchanged, so the substituted equations have degrees at most ten, twelve and $6\delta_i$ in the three groups of equations. Every original solution has exactly $6^B4^R3^w$ lifts. Dividing the B\'ezout bound by this number gives \eqref{eq:exwidth}, since
\[
 \frac{10^P12^{B+R-P}6^w}{6^B4^R3^w}=2^b(3/2)^R(5/6)^P.
\] These changes depend only on the characteristic and the displayed hypotheses, and apply to both parameter choices below.

\subsection{Prescribed columns}

\begin{proposition}\label{prop:oneexample}
For every sufficiently large fixed integer $s$, there are fixed first-order formulas with parameters defining bipartite graphs over every sufficiently large finite field $\F_q$, with both parts of size at most $2q^s$ and
\[
 |E|=(1+o(1))q^{2s-1}.
\]
No $s$ distinct columns have $1+\lfloor2^{s+40\sqrt s}\rfloor$ common rows. The parameter lengths depend on $s$ and are independent of $q$.
\end{proposition}

\begin{proof}
Use the preceding cut estimate with
\[
 S=B=s,\qquad T=2s^2,\qquad P=R=0.
\]
Its size conditions hold, with $2(B+R)^2=T$, and there are $s$ main equations. Here $w=u+v$ and the ambient row space has dimension $s+w$. Independently choose the $w$ terminal equations, and let $Z$ be their common zero set in $\F_q^{s+w}$. Each terminal polynomial space contains constants and linear forms. Evaluation at a point is uniform, and evaluations at two distinct points are independent. Consequently
\[
 \mathbb E|Z|=q^s,\qquad \operatorname{Var}|Z|\le q^s,
\]
so $|Z|=(1+o(1))q^s$ with probability tending to one.

Take $\F_q^s$ as the column set. To assign equations to its labels using a fixed number of coefficients, choose, independently for every monomial $m$ in the specified basis of $\mathcal H$, a uniform polynomial $A_m(a)$ of total degree at most $s-1$ in $s$ label variables. Put
\[
 f_a(z)=\sum_m A_m(a)m(z).
\]
Join the column $a$ to the row $z\in Z$ when $f_a(z)=0$. For any $s$ distinct labels, evaluation of polynomials of degree at most $s-1$ onto those labels is surjective. Indeed, for each chosen label multiply $s-1$ affine linear factors, each equal to one there and zero at one of the other labels. Thus the $s$ associated equations are independent uniform elements of $\mathcal H$, independently of the terminal equations.

There are at most $q^{s^2}$ ordered lists to consider. By \eqref{eq:exfailure} their total failure probability is at most
\[
 q^{s^2}\big(q^{-4s^2}+O_s(q^{-2s^2})\big)=o(1).
\]
On success every list has at most $2^{s+w}\prod_i\delta_i$ common rows. The numerical calculation in \cite[Section~3, proof of Theorem~1]{Cut}, with $a=1$, gives
\begin{equation}\label{eq:exsidewidth}
 2^{s+w}\prod_i\delta_i\le2^{s+40\sqrt s}.
\end{equation}
Indeed \eqref{eq:exterminal} bounds the excess in the binary logarithm
over $s$ by $3u+6v+2\log_2T$. Dividing by $\sqrt{s}$ gives a limit
$3\sqrt{12}+6\cdot48^{1/4}<40$.

Conditional on $Z$, distinct edge indicators are pairwise independent. For different column labels this follows from two-point interpolation in the label variables. For the same label and different rows it follows from constants and linear forms in $\mathcal H$. The conditional edge count therefore has mean $q^{s-1}|Z|$ and variance at most this mean. Chebyshev's inequality gives the asserted edge asymptotic with probability tending to one. Intersect this event with the size and cut events, rather than conditioning independence on their success. Choose any outcome in the intersection for each sufficiently large $q$. In particular $|Z|\le2q^s$.

All equations, degrees and coordinate lengths are fixed once $s$ is fixed. Their coefficients are the parameters of the formulas defining $Z$ and incidence. No choice or ordering of field elements is part of those formulas. The integer bound \eqref{eq:exsidewidth} proves the claimed exclusion.
\end{proof}

\subsection{Both orientations}

The symmetric construction requires a set on which every short list has independent evaluations. The only additional loss in small characteristic comes from counting isotropic extensions. We record that loss before applying the construction of~\cite{Cut}.

For any nondegenerate symmetric bilinear form on an $m$-dimensional space over $\F_q$, the number of totally isotropic $i$-spaces is at most
\begin{equation}\label{eq:exisotropic}
 4q^{im-3i^2/2+i/2}.
\end{equation}
After $a$ independent mutually orthogonal vectors have been chosen, their common orthogonal space has dimension $m-a$. Ignoring self-pairing and independence gives at most $q^{m-a}$ choices for the next vector. Divide the resulting product by
$|\GL_i(\F_q)|\ge q^{i^2}/4$ to obtain \eqref{eq:exisotropic}. This works for alternating forms as well. If $W$ is totally isotropic, the form on $W^\perp/W$ is nondegenerate, since the radical of its restriction to $W^\perp$ is $W$.

We specify how the counting argument of \cite[Lemmas~8--10]{Cut}
changes. Let $4\le\ell\le s$ and $q>\max(128,2s)$. For an ordered
minimally dependent tuple, write its points as columns and let
$a_i\ne0$ be the coefficients of a dependence. Take orthogonals
for the form $\sum a_i u_i v_i$. Let $U$ be spanned by the row of
ones and the $x$-rows, and let $V$ be spanned by all these rows and
the $y$-rows. Testing the constant, linear and quadratic monomials
gives $V\subseteq V^\perp$. The cubics in $x$ then give
$U^2\subseteq U^\perp$, where multiplication is coordinatewise.
Both statements include monomials with repeated indices. Neither
uses polarization.

The compression in \cite[Lemma~8]{Cut} uses only bilinear algebra.
In particular, a bordered minor of a pencil of maximum rank $r$
has degree at most $r+1\le\ell+1<q$. In the flag count of
\cite[Lemma~9]{Cut} the one estimate sensitive to characteristic is
the count of totally isotropic extensions in a nondegenerate quotient.
In place of $2^{i+2}q^{im-3i^2/2-i/2}$ we can use
\eqref{eq:exisotropic} in \emph{every} characteristic. The cost
in the exponent is at most $i\le\ell/2$.

Here are the error terms from that count. Put $D_0=\ell/2$,
$k=\dim U$, $c=\dim V$, $\epsilon=D_0-c$, $A=D_0-k$ and
$\Delta=\ell-\dim(UV)$. With
$\psi=A\min(k,A)/2$ and $\theta=(\Delta-3\epsilon)_+/D_0$,
the base-$q$ logarithm of the number of flags with these dimensions
is at most
\[
 kA+A^2/2+3D_0\epsilon-\theta\psi+\eta_\ell+\ell/2,\qquad
 \eta_\ell=
 \begin{cases}
  \ell^2/2+2&\ell<100,\\
  9.6\ell^{3/2}&\ell\ge100 .
 \end{cases}
\]
For the short range simply count two arbitrary subspaces, since
$0\le\theta\le1$ and $\psi\le A^2/2$. For $\ell\ge100$ put
$p_0=\lceil\sqrt{\ell+2}\rceil\le1.1\sqrt\ell$. In the explicit error
estimate of \cite[Lemma~9]{Cut}, the two compression records cost at
most $4p_0\ell$. Restoring $\nu\le4p_0-2$ dimensions costs at most
$k\nu+(\ell-k)\nu$. The support and counting errors there give
\[
 8p_0\ell+(4\sqrt\ell+1)D_0/8+1.28\ell\le 9.6\ell^{3/2},
\]
using $\log_2 q>7$. The term $\ell/2$ above is additional to this
allowance.

\begin{proposition}\label{prop:twoexample}
Put $\Lambda=4(135/16)^{1/16}$. For every sufficiently large fixed integer $s$, fixed first-order formulas with parameters define bipartite graphs over every sufficiently large finite field, with both parts of size at most $2q^s$ and at least $(1-o(1))q^{2s-1}$ edges, containing no $K_{s,t}$ in either orientation for
\[
 t=1+\lfloor\Lambda^s2^{84\sqrt s}\rfloor.
\]
The parameter lengths are fixed independently of the field.
\end{proposition}

\begin{proof}
Use \cite[Sections~5--6]{Cut} with $d=2$ and $S=s$, so that the local parameters of the cut estimate are
\[
 T=12s^2,\quad P=\lceil s/16\rceil,\quad R=\lceil s/4\rceil,
 \quad B=2s+P-R,\quad w=2u+v.
\]
The raw vertex set $Z\subseteq\F_q^b$ has $b=2s+P+w$ coordinates and is cut out by $P$ equations in $\mathcal C$, $s$ equations in $\mathcal H$, and $w$ terminal equations. Its expected size is $q^s$ and its variance is at most $q^s$. Check the cut hypotheses separately for these parameters. We have $B-P=2s-R\ge s$, $P\le R$, and $B+R=2s+P\le2.1s$ for sufficiently large $s$. Hence $2(B+R)^2\le12s^2$. Also $w=O(\sqrt s)$, so $w\le4s$ eventually.

We now count minimal dependences as in \cite[Lemma~10]{Cut}.
Their length $\ell$ is at least four by quadratic interpolation.
Keep the notation just introduced, and put $L_0=R+w$ and $D=b-s$.
The $\mathcal C$ evaluations have rank $\ell-\Delta$ because their
rows span $UV$. Each of the other $D-P$ equations contributes rank
at least $\ell-1$, since its space contains $\mathcal H$.
For fixed $k,c,\Delta$ the normalized expected number of tuples
(the expectation divided by $q^s$) has logarithm to base $q$ at most
\begin{align*}
 &(\ell-1)+L_0 k+(b-L_0)c-D(\ell-1)+P(\Delta-1)-s\\
 &\hspace{10mm}{}+kA+A^2/2+3D_0\epsilon-\theta\psi+\eta_\ell+\ell/2 .
\end{align*}
The first three terms count the coefficients up to scaling and the
coordinate rows after fixing the flag. To see the cancellation put
$\phi=A(D_0-L_0)-A^2/2$. Since $L_0\ge\max(D_0/2,k-1)$,
$\phi\le\min(Ak/2,A^2/2+A)\le\psi+A$.
Also $\psi\le D_0^2/8\le P D_0$, whence
\[
 \phi-\theta\psi+P\Delta\le (1-\theta)\psi+A+
        P(\theta D_0+3\epsilon)\le P D_0+A+3P\epsilon .
\]
Using $b-L_0\ge3D_0+3P$ and $A\le D_0-1$, we get the bound
\[
 -w(D_0-1)+\eta_\ell+(\ell-1)+(D_0-1)+\ell/2
 \le -\ell\sqrt s/20+\ell/2 .
\]
Indeed $w\ge21\sqrt s$. For $\ell<100$ the three terms after
$-w(D_0-1)$ and before $\ell/2$ sum to at most $5.2\ell^{3/2}$,
and $D_0-1\ge\ell/4$. For $\ell\ge100$ use $10\ell^{3/2}$ and
$D_0-1\ge0.49\ell$.

There are at most $\ell^3/4$ choices of $(k,c,\Delta)$ because
$1\le k\le c\le\ell/2$ and $1\le\Delta\le\ell$, the latter since
$\mathbf1\in(UV)^\perp$. For fixed $s\ge400$ the exponent is at most
$-\ell/2$. Summing over $4\le\ell\le s$ gives $O_s(q^{-2})$.
Delete every point belonging to any such tuple and call the remainder
$Z'$. Each tuple costs at most $s$ deletions, so the expected number
deleted is $O_s(q^{s-2})$. Markov's inequality and the variance bound
give $|Z'|=(1+o(1))q^s$ with probability tending to one. Every list
of at most $s$ distinct points of $Z'$ has independent evaluations.

This deletion is definable without an auxiliary ordering. For each of the finitely many lengths from four to $s$, test whether the point occurs in a tuple of distinct raw points whose evaluation matrix is dependent and all proper sublists are independent. Ranks are expressed by minors of a matrix of fixed size. Quantifying over these tuples and taking the complement defines $Z'$ by a single fixed ring formula.

Let $V=\mathcal H^*$ and let $v_z\in V$ denote evaluation at $z$. Choose a uniform functional $G$ on $\Sym^2V$, independently of every vertex equation. Give a pair of distinct points colour $G(v_zv_{z'})$.
For a basis $e_i$ and coordinates $v_z=(a_i)$, $v_{z'}=(b_i)$ this is
\[
  \sum_i a_i b_iG(e_i^2)+\sum_{i<j}(a_i b_j+a_j b_i)G(e_i e_j).
\]
This formula is symmetric also in characteristic two.
The proof of \cite[Lemma~11]{Cut} applies in characteristic two as well. Call an ordered list of $s$ ambient points eligible when the evaluation
vectors are independent. We have $\dim\mathcal H>b>s$. For the span
$U$ of an eligible list choose a complement $W$ in $V$. The products $v_iw$, for basis vectors $w$ of $W$, are independent in the direct summand $U\otimes W$ of $\Sym^2V$. Consequently the $s$ specialized equations have uniform law on an affine subspace of $\mathcal H^s$ of codimension at most $s^2$. No averaging over permutations is used.

Apply the cut estimate to the remaining vertex equations and these specialized equations, after first fixing successful initial $\mathcal C$ equations. Their number is $2s=B+R-P$. For a fixed eligible ambient list and prescribed colours the probability comparison costs at most $q^{s^2}$. There are at most $q^{bs}$ ambient lists and $q^s$ colour patterns. Since $b\le7s$ eventually, the union bound is at most
\[
 q^{bs+s+s^2}\big(q^{-2T}+O_s(q^{-T})\big)=o(1),
 \qquad T=12s^2.
\]
The initial cone condition fails with probability $o(1)$ as well. The union is taken over ambient lists before imposing vertex membership, so the independence of $G$ from the vertex equations is preserved. On success every eligible list has at most the integer part of \eqref{eq:exwidth} common solutions of any prescribed colours. The calculation in \cite[Section~6, proof of Theorem~3]{Cut}, for $d=2$, gives
\[
 2^b(3/2)^R(5/6)^P\prod_i\delta_i
 \le \Lambda^s2^{84\sqrt s}.
\]
Indeed $2^b(3/2)^R(5/6)^P=4^s2^w(3/2)^R(5/3)^P$.
Rounding $P,R$ up costs at most two bits. By \eqref{eq:exterminal}
the total excess in the binary logarithm over $s\log_2\Lambda$ is at
most $2+3w+3v+2\log_2T$. After division by $\sqrt s$ this tends to
$6\sqrt{72}+6\cdot288^{1/4}<76$, giving the stated bound. These estimates and the size and deletion events hold simultaneously with probability tending to one.

Fix a successful outcome and take two labelled copies of $Z'$. Join two vertices with different underlying points when their colour is a densest colour $\gamma$. Averaging over the $q$ colours gives at least
\[
 \frac{|Z'|(|Z'|-1)}q=(1-o(1))q^{2s-1}
\]
bipartite edges. Deleting the diagonal ensures that the underlying point sets of the two parts of any complete bipartite subgraph are disjoint. Any $s$ vertices on either side therefore give an eligible list and have at most $\lfloor\Lambda^s2^{84\sqrt s}\rfloor$ common neighbours. This proves both exclusions.

The coefficients of the vertex equations, the functional $G$, and the selected colour $\gamma$ form a parameter tuple of fixed length. The deletions and the inequality between underlying points are fixed formulas. Choose the successful outcome separately in every sufficiently large field. All estimates above depend on $s$ but are uniform in the characteristic, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
By Theorem~\ref{thm:packing}, a family attaining positive density
at the stated scale and avoiding the prescribed rectangle must have
$t>T_s$. Thus $\tau(s)\ge 2^{\lceil s/48\rceil}-1$. Clearly
$\tau(s)\le\tau_p(s)$, and Proposition~\ref{prop:oneexample}
gives the upper bound over extensions of each prime field.
For the two-orientation assertion in the introduction, use instead
Proposition~\ref{prop:twoexample}.
\end{proof}

\section{Further questions}\label{sec:questions}

The bounds leave a gap between $1/48$ and $1$ in the exponential
rate of the prescribed threshold. Is
\[
                 \log_2\tau(s)=(1+o(1))s?
\]
One way to approach this question is to ask how small the ordinary
degree $D_P$ can be when the row incidence has no large linear
concentrations. The proof loses a substantial factor when the normal
image has small dimension. In that case we treated the two kinds of
components on a row divisor separately. A bound on their joint
variation could improve the rate.

It is also natural to ask what happens if both vertex sets are
selected arbitrarily. In our proof only the columns were selected
in this way. A tuple of columns can have many rational common rows
without any of them belonging to an independently chosen set. The
regularity argument of Section~\ref{sec:transfer} counts tuples of
inputs and gives no such control on their witnesses.

Finally, a definable family in this paper uses a fixed formula for
each $s$, with the field scale tied to the part sizes. The results
leave open whether an unrestricted graph construction can attain
the K\H{o}v\'ari--S\'os--Tur\'an exponent for subexponential $t$.
In particular the exponential lower bound proved here does not apply
to all graphs on sets of size $q^s$.

\paragraph{Proofs and checks.}
The proofs are mathematical arguments. The accompanying programs
illustrate specializations and finite-field identities and check
numerical comparisons. The results do not rely on a finite search.

\paragraph{Disclosure.}
The author used AI in the research, verification and preparation of
this article and takes responsibility for its contents.

\phantomsection

\end{document}